\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{cyc5-circular-flow}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{cyc5-circular-flow}{Author block patch failed}{}}
\makeatother
\usepackage{enumitem,needspace,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.markings}
\tikzset{
  wire/.style={line width=.48pt},
  current/.style={wire,postaction={decorate},
    decoration={markings,mark=at position .52 with {\arrow{Stealth[length=3.0pt,width=2.8pt]}}}},
  reading/.style={font=\footnotesize,inner sep=.75pt,fill=white},
  socket/.style={font=\scriptsize,inner sep=1.2pt},
  fragment/.style={draw,rounded corners=1.6pt,fill=black!4,
    minimum width=1.38cm,minimum height=.92cm,inner sep=0pt,font=\normalsize}
}

\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Problem,sibling=theorem,style=definition]{problem}

\AtBeginDocument{%
  }
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\setcitestyle{numbers,square}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{problem}{Problem}{Problems}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{figure}{Figure}{Figures}
\crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}
\setcaptionfont{\normalfont\footnotesize\raggedright}

\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{cyc5-circular-flow}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{cyc5-circular-flow}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{cyc5-circular-flow}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{cyc5-circular-flow}{Margin overlay patch failed}{}}
\makeatother

\newcommand{\Phic}{\Phi_{\mathrm{c}}}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\PG}{\mathrm{PG}}
\newcommand{\bd}{\partial}

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@GTZ98\endcsname{%
  L.~A.~Goddyn, M.~Tarsi and C.-Q.~Zhang.
  \href{https://doi.org/10.1002/(SICI)1097-0118(199807)28:3<155::AID-JGT5>3.0.CO;2-J}{%
    \emph{On $(k,d)$-colorings and fractional nowhere-zero flows}}.
  J.~Graph Theory \textbf{28}(3) (1998), 155--161.}
\expandafter\def\csname paper@Tut54\endcsname{%
  W.~T.~Tutte.
  \href{https://doi.org/10.4153/CJM-1954-010-9}{%
    \emph{A contribution to the theory of chromatic polynomials}}.
  Canad. J.~Math. \textbf{6} (1954), 80--91.}
\expandafter\def\csname paper@LS11\endcsname{%
  R.~Luko\v{t}ka and M.~\v{S}koviera.
  \href{https://doi.org/10.1002/jgt.20551}{%
    \emph{Snarks with given real flow numbers}}.
  J.~Graph Theory \textbf{68}(3) (2011), 189--201.}
\expandafter\def\csname paper@LS08\endcsname{%
  R.~Luko\v{t}ka and M.~\v{S}koviera.
  \href{https://doi.org/10.1002/jgt.20320}{%
    \emph{Real flow number and the cycle rank of a graph}}.
  J.~Graph Theory \textbf{59}(1) (2008), 11--16.}
\expandafter\def\csname paper@Ste01\endcsname{%
  E.~Steffen.
  \href{https://doi.org/10.1002/1097-0118(200101)36:1<24::AID-JGT3>3.0.CO;2-Q}{%
    \emph{Circular flow numbers of regular multigraphs}}.
  J.~Graph Theory \textbf{36}(1) (2001), 24--34.}
\expandafter\def\csname paper@GMM20\endcsname{%
  J.~Goedgebeur, D.~Mattiolo and G.~Mazzuoccolo.
  \href{https://doi.org/10.1016/j.disc.2020.112026}{%
    \emph{Computational results and new bounds for the circular flow number of snarks}}.
  Discrete Math. \textbf{343}(10) (2020), 112026.
  Statement and table numbers refer to arXiv:1909.09870v1.}
\expandafter\def\csname paper@Moh03\endcsname{%
  B.~Mohar.
  \href{https://users.fmf.uni-lj.si/mohar/Problems/P03034CircularFlowConjecture.html}{%
    \emph{The strong circular 5-flow conjecture}}.
  Problem of the Month, March--April 2003.}
\expandafter\def\csname paper@MR06\endcsname{%
  E.~M\'a\v{c}ajov\'a and A.~Raspaud.
  \href{https://doi.org/10.1002/jgt.20162}{%
    \emph{On the strong circular 5-flow conjecture}}.
  J.~Graph Theory \textbf{52}(4) (2006), 307--316.}
\expandafter\def\csname paper@EMT16\endcsname{%
  L.~Esperet, G.~Mazzuoccolo and M.~Tarsi.
  \href{https://doi.org/10.4310/JOC.2016.v7.n2.a12}{%
    \emph{The structure of graphs with circular flow number 5 or more, and the
    complexity of their recognition problem}}.
  J.~Comb. \textbf{7}(2--3) (2016), 453--479.}
\expandafter\def\csname paper@GMM21\endcsname{%
  J.~Goedgebeur, D.~Mattiolo and G.~Mazzuoccolo.
  \href{https://doi.org/10.1002/jgt.22641}{%
    \emph{A unified approach to construct snarks with circular flow number 5}}.
  J.~Graph Theory \textbf{97}(1) (2021), 47--69.
  Statement numbers refer to arXiv:1804.00957v1.}
\expandafter\def\csname paper@BGHM13\endcsname{%
  G.~Brinkmann, J.~Goedgebeur, J.~H\"agglund and K.~Markstr\"om.
  \href{https://doi.org/10.1016/j.jctb.2013.05.001}{%
    \emph{Generation and properties of snarks}}.
  J.~Combin. Theory Ser.~B \textbf{103}(4) (2013), 468--488.}
\expandafter\def\csname paper@Jae85\endcsname{%
  F.~Jaeger.
  \href{https://doi.org/10.1016/S0304-0208(08)72993-1}{%
    \emph{A survey of the cycle double cover conjecture}}.
  In: B.~R.~Alspach and C.~D.~Godsil (eds.), Cycles in Graphs,
  Ann. Discrete Math.~\textbf{27}, North-Holland, 1985, 1--12.}
\expandafter\def\csname paper@NS96\endcsname{%
  R.~Nedela and M.~\v{S}koviera.
  \href{https://doi.org/10.1002/(SICI)1097-0118(199607)22:3<253::AID-JGT6>3.0.CO;2-L}{%
    \emph{Decompositions and reductions of snarks}}.
  J.~Graph Theory \textbf{22}(3) (1996), 253--279.}
\expandafter\def\csname paper@Kon16\endcsname{%
  D.~K\H{o}nig.
  \href{https://doi.org/10.1007/BF01456961}{%
    \emph{\"Uber Graphen und ihre Anwendung auf Determinantentheorie und
    Mengenlehre}}.
  Math. Ann. \textbf{77}(4) (1916), 453--465.}
\expandafter\def\csname paper@Luk24\endcsname{%
  R.~Luko\v{t}ka.
  \href{https://doi.org/10.1016/j.disc.2023.113792}{%
    \emph{Circular flow number of Goldberg snarks}}.
  Discrete Math. \textbf{347}(3) (2024), 113792.}
\expandafter\def\csname paper@BL16\endcsname{%
  A.~Ban and N.~Linial.
  \href{https://doi.org/10.1002/jgt.21909}{%
    \emph{Internal partitions of regular graphs}}.
  J.~Graph Theory \textbf{83}(1) (2016), 5--18.}
\expandafter\def\csname paper@HK56\endcsname{%
  A.~J.~Hoffman and J.~B.~Kruskal.
  \href{https://doi.org/10.1515/9781400881987-014}{%
    \emph{Integral boundary points of convex polyhedra}}.
  In: H.~W.~Kuhn and A.~W.~Tucker (eds.), Linear Inequalities and Related Systems,
  Princeton Univ. Press, 1956, 223--246.}
\expandafter\def\csname paper@Koc02\endcsname{%
  M.~Kochol.
  \href{https://doi.org/10.1006/eujc.2001.0563}{%
    \emph{Superposition and constructions of graphs without nowhere-zero $k$-flows}}.
  European J.~Combin. \textbf{23}(3) (2002), 281--306.}
\expandafter\def\csname paper@MRS22\endcsname{%
  J.~Maz\'ak, J.~Rajn\'ik and M.~\v{S}koviera.
  \href{https://doi.org/10.37236/10917}{%
    \emph{Morphology of small snarks}}.
  Electron. J.~Combin. \textbf{29}(4) (2022), P4.30.}
\expandafter\def\csname paper@PZ03\endcsname{%
  Z.~Pan and X.~Zhu.
  \href{https://doi.org/10.1002/jgt.10124}{%
    \emph{Construction of graphs with given circular flow numbers}}.
  J.~Graph Theory \textbf{43}(4) (2003), 304--318.}
\expandafter\def\csname paper@MS21Flow\endcsname{%
  E.~M\'a\v{c}ajov\'a and M.~\v{S}koviera.
  \href{https://doi.org/10.1137/20M1359407}{%
    \emph{Perfect matching index versus circular flow number of a cubic graph}}.
  SIAM J.~Discrete Math. \textbf{35}(2) (2021), 1287--1297.}

\title[Graph Puzzles V.1-preview: Circular flow numbers of cyclically 5-edge-connected snarks]
{Graph Puzzles V.1-preview: Circular flow numbers of cyclically $5$-edge-connected snarks}
\author{Nikolay Ulyanov + AI-Slop}
\date{24 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles V.1-preview: Circular flow numbers of cyclically 5-edge-connected snarks},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  pdfsubject={GP V.1: Circular flow numbers of cyclically 5-edge-connected snarks},
  colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}

\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
For every rational number $\rho$ with $4<\rho\le 14/3$ we construct infinitely many pairwise non-isomorphic snarks of girth $5$ and cyclic edge-connectivity $5$ with circular flow number $\rho$, all of them strong in the sense of Jaeger. Together with the Petersen graph, they show that the circular flow numbers of cyclically $5$-edge-connected snarks include every rational number in $(4,14/3]$ and the number $5$. We also describe a strong snark of order $184$ with girth $5$, cyclic edge-connectivity $5$ and circular flow number $14/3$. The constructions start from a $5$-pole, a cubic graph with five dangling edges; it has order $61$ and is assembled from seven $5$-poles derived from the Petersen graph, and the flows through it are bounded by a cut inequality in the Petersen graph.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

We show that every rational number $\rho$ with $4<\rho\le14/3$ is the
circular flow number of infinitely many snarks of cyclic
edge-connectivity $5$, all of them strong in the sense of Jaeger
(\cref{thm:main}). We first recall the notions involved.

A \emph{circular nowhere-zero $r$-flow} on a graph is an orientation of
its edges together with an assignment of real values in $[1,r-1]$ to the
edges such that, at every vertex, the values on the incoming edges and
on the outgoing edges have the same sum. The \emph{circular flow number}
$\Phic(G)$ of a bridgeless graph $G$ is the infimum of the numbers $r$
for which $G$ has such a flow. Goddyn, Tarsi and Zhang~\bothcite{GTZ98}
showed that this infimum is attained and rational, and that its ceiling
is the least integer $k$ for which $G$ has a nowhere-zero $k$-flow.
Tutte's $5$-flow conjecture~\bothcite{Tut54} thus asserts that
$\Phic(G)\le5$ for every bridgeless graph $G$.

Pan and Zhu~\bothcite{PZ03} showed that every rational number between
$2$ and $5$ is the circular flow number of some graph. A cubic graph
has a nowhere-zero $4$-flow if and only if it is $3$-edge-colourable
(\cref{lem:colouring}), so among cubic graphs the values above $4$ belong
to the graphs without a $3$-edge-colouring. A \emph{snark} is a
connected cubic graph of girth at least five and cyclic
edge-connectivity at least four that has no $3$-edge-colouring.
By a theorem of Luko\v{t}ka and \v{S}koviera~\bothcite{LS11} every
rational number in $(4,5]$ is the circular flow number of infinitely
many snarks.

We study the same question for snarks of cyclic edge-connectivity at
least five. The Petersen graph is such a snark, and Luko\v{t}ka and
\v{S}koviera~\bothcite{LS08} record as their Corollary~2.6 the
well-known fact that its circular flow number is $5$. Maz\'ak, Rajn\'ik
and \v{S}koviera~\bothcite{MRS22} recall in their Section~6 that the
flower snark $J_5$ has a single cycle-separating $5$-edge-cut and that
$J_{2k+1}$ is cyclically $6$-edge-connected for $k\ge3$. For the flower
snarks $J_{2k+1}$ with $k\ge2$, Theorem~2.9 of
Steffen~\bothcite{Ste01} gives $\Phic(J_{2k+1})\le4+1/k$, and equality holds by
\citep[Theorem~3.1]{LS08}. The values $5,9/2,13/3,17/4,\dots$ are thus
attained by cyclically $5$-edge-connected snarks. For the Goldberg
snarks $G_{2k+1}$ with $k\ge2$, Goedgebeur, Mattiolo and
Mazzuoccolo~\bothcite{GMM20} conjectured in their Conjecture~6.2 and
Luko\v{t}ka~\bothcite{Luk24} proved that $\Phic(G_{2k+1})=4+1/(k+1)$.
Both families give only values of the form $4+1/k$.

Jaeger~\bothcite{Jae85} calls a snark $G$ \emph{strong} if for every
edge $e$ of $G$ the cubic graph $G\ast e$, obtained from $G$ by deleting $e$ and
suppressing the two resulting vertices of degree two, has no
$3$-edge-colouring. Brinkmann, Goedgebeur, H\"agglund and
Markstr\"om~\bothcite{BGHM13} note in their Section~4.7 that, by a
theorem of Celmins, a smallest counterexample to the cycle double cover
conjecture is a strong snark, and they find that the smallest strong
snarks have order $34$. Our main result is the following.

\begin{theorem}\label{thm:main}
For every rational $\rho$ with $4<\rho\le14/3$ there are infinitely many
pairwise non-isomorphic strong snarks of girth $5$ and cyclic
edge-connectivity $5$ with circular flow number $\rho$.
\end{theorem}

Since the Petersen graph has circular flow number $5$, the theorem has
the following consequence.

\begin{corollary}\label{cor:spectrum}
The circular flow numbers of cyclically $5$-edge-connected snarks include
every rational number in $(4,14/3]$ and the number $5$.
\end{corollary}

The proof of \cref{thm:main} has three parts. The first, in
\cref{sec:petersen,sec:small}, constructs a cubic $5$-pole $L$ on $61$
vertices from seven $5$-poles obtained from the Petersen graph, the
triads and negators of \citep{MRS22}. Two of the dangling edges of $L$
form an input pair and two form an output pair. We scale an $r$-flow
with $r<14/3$ by $14/r$ and reduce modulo $14$. On each pair we sum
the two representatives in $(3,11)$ and subtract $14$, directing the
input pair inwards and the output pair outwards. We show that if the
absolute value of the input sum is less than four, that of the output
sum is less than three. Now
join $m$ copies of $L$ in a cycle, each output pair to the next input
pair, attach the fifth dangling edge of every copy to a new vertex $z$,
and call the resulting graph $H_m$. In a circular nowhere-zero $r$-flow
on $H_m$ with $r<14/3$ the sums on consecutive pairs would have to
alternate in sign around the cycle of copies. For odd $m$ this is
impossible, so $H_m$ has circular flow number at least $14/3$. The
estimates behind this come from the cut inequality that gives the
circular flow number of the Petersen graph, applied to the five edges
that leave a path on three vertices. The graph $H_3$ is cubic. It is a
strong snark of order $184$ with girth $5$, cyclic edge-connectivity $5$
and circular flow number $14/3$ (\cref{prop:g184}). In
\cref{sec:remarks} we show that the least order of a cyclically
$5$-edge-connected snark with this circular flow number is at least
$38$.

The second part, in \cref{sec:descent}, starts from $H_5$, in which
$z$ has degree five. By contracting edges and then composing
two-terminal graphs in series and in parallel, in the manner of Pan and
Zhu, it produces for every rational $\rho\in(4,14/3]$ a multigraph with
circular flow number exactly $\rho$ that inherits from $H_5$ two
conditions on its edge cuts of size at most four. In the third part, in
\cref{sec:projective,sec:cubic}, the vertices of degree greater than
three are replaced by cubic multipoles, as in the work of Luko\v{t}ka
and \v{S}koviera, and copies of the resulting multipole are joined along
the incidence graph of a projective plane. This yields infinitely many
cubic graphs with the same circular flow number and gives the three
disjoint uncolourable multipoles from which we deduce that the snarks
are strong. \Cref{sec:remarks} discusses the interval $(14/3,5)$ and the
least orders of snarks with a given circular flow number. The
two appendices contain a flow on the snark of order $184$ and the proof
of a cut property of $L$.

\section{Flows on multipoles}\label{sec:flows}

\subsection{Multipoles}
We use the multipoles of Nedela and \v{S}koviera~\bothcite{NS96}
throughout. A \emph{multipole} $M$ consists of a finite set $V(M)$ of vertices and a
finite set $E(M)$ of edges. Each of the two ends of an edge either is
incident with a vertex or is a \emph{free end}. An edge with exactly one
free end is a \emph{dangling edge}, an edge with two free ends is an
\emph{isolated edge}, and an edge with no free end is an \emph{internal
edge}. A multipole is \emph{cubic} if every vertex is
incident with exactly three ends of edges. A \emph{$k$-pole} is a
multipole with $k$ free ends, so a cubic $0$-pole is a cubic graph. To
\emph{join} two dangling edges is to identify their free ends, which
produces one edge between the two vertices they are incident with. To
\emph{sever} an internal edge is to replace it by two dangling
edges, one at each of its ends.

For a cubic graph $G$ and $U\subseteq V(G)$, the multipole $G\langle U\rangle$
has vertex set $U$, every edge of $G$ with both ends in $U$, and, for each edge
of $G$ with exactly one end in $U$, a dangling edge at that end.

For a multipole $M$ and $W\subseteq V(M)$, the \emph{boundary}
$\bd_M W$ is the set of edges of $M$ with exactly one end incident with a
vertex of $W$; dangling edges at vertices of $W$ belong to it. We write
$M[W]$ for the graph formed by the vertices of $W$ and the edges with
both ends in $W$. If $M$ is cubic and $M[W]$ is a forest with $t$
vertices and $c$ components, counting ends of edges gives
\begin{equation}\label{eq:forest}
  |\bd_M W|=3t-2(t-c)=t+2c .
\end{equation}
For a graph $G$, the edge cut $\bd_G W$ is \emph{cyclic} if both $G[W]$
and $G-W$ contain cycles. A graph is \emph{cyclically
$k$-edge-connected} if every cyclic edge cut has at least $k$ edges, and
its \emph{cyclic edge-connectivity} $\lambda_c(G)$ is the largest such
$k$. The cubic multipoles $M$ from which we build cyclically
$5$-edge-connected graphs satisfy the cut condition
\begin{equation}\label{eq:cycle-boundary}
 |\bd_M W|\ge5 \quad\text{whenever }M[W]\text{ contains a cycle}.
\end{equation}

\subsection{Flows}
Fix a reference orientation of the edges of a multipole $M$ in which
every dangling edge is directed away from its vertex. For an assignment
$f$ of real numbers or of residues to the edges, the divergence $(\bd
f)(x)$ at a vertex $x$ is the sum of the values on the edges leaving $x$
minus the sum of the values on the edges entering $x$. A \emph{real
flow} is an assignment $f\colon E(M)\to\R$ with $\bd f=0$, and a
\emph{modular flow} with modulus $r>0$ is an assignment $f\colon
E(M)\to\R/r\Z$ with $\bd f=0$. Reversing the reference orientation of an
edge and negating its value preserves both conditions, so a flow has a
well-defined value on every edge in each of its two directions. On a
dangling edge we always take the value in the direction away from its
vertex, the \emph{outward value}, and the two free ends of an isolated
edge carry opposite values. Summing the conservation equations over all
vertices shows that the outward values on the dangling edges of $M$ sum
to zero.

A real flow $f$ with $1\le |f(e)|\le r-1$ for every edge $e$, dangling
edges included, is a circular nowhere-zero $r$-flow: reversing the
edges with negative values gives the formulation of the introduction.
Such a flow is also a circular nowhere-zero $r'$-flow for every
$r'>r$.
A modular flow with modulus $r$ in which every value has a
representative in $[1,r-1]$ is a \emph{circular nowhere-zero modular
$r$-flow}. For integers $p,q$ with $p>4q>0$, a \emph{modular
$(p,q)$-flow} is a modular flow with modulus $p$ in which every value has
a representative in $[q,p-q]$; dividing by $q$ turns it into a circular
nowhere-zero modular $p/q$-flow. A modular $(p,q)$-flow is \emph{strict}
if every value has a representative in the open interval $(q,p-q)$. We
write $\|x\|_p$ for the \emph{norm} of $x\in\R/p\Z$, its distance
from zero on the circle, so that the two conditions read $\|f(e)\|_p\ge q$ and
$\|f(e)\|_p>q$.

A circular nowhere-zero modular $r$-flow on a cubic graph $G$ restricts
to a flow of the same kind on $G\langle U\rangle$ for every
$U\subseteq V(G)$: the value on each dangling edge is the value on the
corresponding edge of $G$ in the direction away from $U$. We also
consider flows between two distinct vertices of a graph, its
\emph{terminals}, for which conservation is required at every vertex
other than the terminals. The divergence at the first terminal is then
the negative of the divergence at the second, and we call it the flow
value between the terminals.

The integrality theorem of Hoffman and Kruskal~\bothcite{HK56} for
totally unimodular matrices contains the next lemma, because the
vertex--edge incidence matrix of an oriented multigraph is totally
unimodular.

\begin{lemma}[{\citep[Theorem~2]{HK56}}]\label{lem:integral-bounds}
Let $G$ be a multigraph with a reference orientation, and let integral
lower and upper bounds on the edges and integral divergences at the
vertices be prescribed. Every vertex of the polytope of real assignments
with these bounds and divergences is integral.
\end{lemma}

For integer moduli the following lifting of modular flows to real flows
goes back to Tutte~\citep[p.~83]{Tut54}. Esperet, Mazzuoccolo and
Tarsi~\bothcite{EMT16} state the general form without proof as their
Proposition~10 and observe that it can be deduced from Tutte's work and is
stated by Pan and Zhu~\citep{PZ03}. We give the short deduction from
\cref{lem:integral-bounds}.

\begin{lemma}\label{lem:lifting}
If a graph $G$ has a circular nowhere-zero modular $r$-flow $f$,
then it has a circular nowhere-zero $r$-flow $g$ with
$g\equiv f\pmod r$. In particular $\Phic(G)\le r$.
\end{lemma}

\begin{proof}
Choose representatives $z(e)\in[1,r-1]$ of the values $f(e)$. Then
$\bd z=rk$ for some $k\in\Z^{V(G)}$, and $h=z/r$ takes values in
$[0,1]$ and satisfies $\bd h=k$. The real assignments with values in
$[0,1]$ and divergence $k$ thus form a nonempty polytope, and by
\cref{lem:integral-bounds} it has a vertex $y$ with values in $\{0,1\}$.
The function $g=z-ry$ satisfies $\bd g=0$, and each
$g(e)\in\{z(e),z(e)-r\}$ satisfies $1\le|g(e)|\le r-1$.
\end{proof}

We use \cref{lem:lifting} in the following form; compare
\citep[Proposition~11]{EMT16}.

\begin{corollary}\label{cor:criterion}
Let $p>4q>0$ be integers. A graph with a modular $(p,q)$-flow and no
strict modular $(p,q)$-flow has circular flow number $p/q$.
\end{corollary}

\begin{proof}
By \cref{lem:lifting}, a graph with a modular $(p,q)$-flow has circular
flow number at most $p/q$. A circular nowhere-zero $r$-flow with
$r<p/q$, multiplied by $p/r$ and reduced modulo $p$, is a strict modular
$(p,q)$-flow, because $p/r>q$.
\end{proof}

A \emph{$3$-edge-colouring} of a cubic multipole assigns one of three
colours to every edge so that the three edges at each vertex receive
distinct colours. Tutte's correspondence between nowhere-zero $4$-flows
and $3$-edge-colourings of cubic graphs~\citep[p.~83]{Tut54} extends to
multipoles in one direction.

\begin{lemma}\label{lem:colouring}
Every $3$-edge-colouring of a cubic multipole yields a nowhere-zero
integer $4$-flow on that multipole. A cubic graph is $3$-edge-colourable
if and only if it has a circular nowhere-zero $4$-flow.
\end{lemma}

\begin{proof}
Let the colours be $1,2,3$. The edges of colours $1$ and $2$ form a
multipole in which every vertex is incident with two ends of edges. Its
components are cycles, paths that begin and end with a dangling edge,
and isolated edges. Orient each component consistently, and let $f_1(e)$
be $1$ or $-1$ on its edges according as this orientation agrees with
the reference orientation or opposes it, and $0$ on the edges of colour
$3$. Define $f_2$ in the same way from the colours $1$ and $3$. Then
$f=f_1+2f_2$ is a real flow with $|f|=1$ on colour $2$, $|f|=2$ on
colour $3$, and $|f|\in\{1,3\}$ on colour $1$.

For a cubic graph this gives a circular nowhere-zero $4$-flow from
every $3$-edge-colouring. Conversely, a cubic graph with a circular
nowhere-zero $4$-flow has an integer-valued one: in an orientation in
which the given flow is positive, the real flows with values in $[1,3]$
form a nonempty polytope, whose vertices are integral by
\cref{lem:integral-bounds}. Tutte's argument~\citep[p.~83]{Tut54} turns
a nowhere-zero integer $4$-flow on a cubic graph into a
$3$-edge-colouring.
\end{proof}

The strong snarks in this paper are recognised by the following
sufficient condition.

\begin{lemma}\label{lem:strong}
Let $G$ be a simple cubic graph and let $W_1,W_2,W_3\subseteq V(G)$ be
pairwise disjoint sets such that no multipole $G\langle W_i\rangle$ has
a $3$-edge-colouring. Then $G\ast e$ has no $3$-edge-colouring for any
edge $e$ of $G$.
\end{lemma}

\begin{proof}
Let $e=uv$, and choose $i$ such that $W_i$ contains neither $u$ nor $v$.
In $G\ast e$ the vertices of $W_i$ and the edges of $G[W_i]$ are
unchanged. Let $a$ and $b$ be the two neighbours of $u$ other than $v$.
Suppressing $u$ replaces the path $aub$ by an edge $ab$, so an edge of
$G$ joining a vertex of $W_i$ to $u$ corresponds to the end of $ab$ at
that vertex; when $a$ and $b$ both lie in $W_i$, the two ends of $ab$
are used. The same holds at $v$, and every other edge of $G$ leaving
$W_i$ is an edge of $G\ast e$. Thus the edges of $G$ leaving $W_i$
correspond to distinct ends of edges of $G\ast e$. A $3$-edge-colouring
of $G\ast e$ therefore colours the edges of $G[W_i]$ and, through these
ends, the dangling edges of $G\langle W_i\rangle$. The result is a
$3$-edge-colouring of $G\langle W_i\rangle$, contrary to the
hypothesis.
\end{proof}

\section{Petersen fragments}\label{sec:petersen}

We take the vertices of the Petersen graph to be the two-element
subsets of $\{1,\dots,5\}$, two of them being adjacent when they are
disjoint. The Petersen graph has girth five and cyclic
edge-connectivity five, and any two nonadjacent vertices have exactly
one common neighbour.

Ban and Linial~\bothcite{BL16} remark that the Petersen graph has no
external bisection. For a cubic graph, an external bisection is a
partition of the vertex set into two parts of equal size in which every
vertex has at most one neighbour in its own part. Their remark comes
without proof, and it is equivalent to the next lemma, on which all
flow estimates of this paper rest.

\begin{lemma}\label{lem:petersen-bisection}
In every partition of the Petersen graph into two sets of five vertices,
one set contains a path on three vertices.
\end{lemma}

\begin{proof}
The five vertices of the first set are two-element subsets of
$\{1,\dots,5\}$, and we view them as the edges of a graph $K$ on the
vertex set $\{1,\dots,5\}$. The second set then consists of the edges of
the complement $\bar K$. Suppose that neither set contains a path
on three vertices. Then every edge of $K$ is disjoint from at most one
other edge of $K$. An edge $xy$ of $K$ meets $d_K(x)+d_K(y)-2$ of the
other four edges, hence $d_K(x)+d_K(y)\ge5$. The same argument in
$\bar K$ gives $d_K(x)+d_K(y)\le3$ for every edge $xy$ of
$\bar K$. Consequently no two distinct vertices of $K$ have degrees
that sum to four.

In particular at most one vertex has degree two. Since the mean degree
is two, some degree is below two and some is above it. Degrees $0$ and
$4$ cannot occur together, and neither can degrees $1$ and $3$. The
degrees therefore lie in $\{0,2,3\}$ or in $\{1,2,4\}$. With $n_i$
vertices of degree $i$, the degree sum is $3n_3+2n_2$ in the first case
and $5+3n_4+n_2$ in the second. Neither equals $10$ when $n_2\le1$.
\end{proof}

\begin{lemma}[{\citep[Corollary~2.6]{LS08}}]\label{lem:petersen-flow}
The Petersen graph has circular flow number $5$.
\end{lemma}

We recall how the lower bound follows from
\cref{lem:petersen-bisection}, because \cref{lem:negator,lem:opened-petersen}
refine this argument. If the circular flow number were less than $5$,
the Petersen graph would have a circular nowhere-zero modular $r$-flow
for some $r<5$. For an edge $e$ and an end
$v$ of $e$, the \emph{outward representative} of $e$ at $v$ is the
representative in $[1,r-1]$ of the value of $e$ directed away from $v$;
the outward representatives at the two ends of an edge sum to $r$. The
three outward representatives at a vertex sum to a multiple of $r$
between $3$ and $3r-3$. For $r<3$ there is no such multiple, so
$3\le r<5$ and the sum is $r$ or $2r$. Subtract $r/2$ from every outward
representative. The resulting \emph{centred values} have absolute value
at most $r/2-1$, they are opposite at the two ends of each edge, and
their sum at each vertex is $-r/2$ or $r/2$. As the centred values of
every edge cancel, five vertices have sum $r/2$ and five have sum
$-r/2$. By \cref{lem:petersen-bisection}, three vertices with the same
sign form a path. The centred values on the five edges that leave this
path, taken at their ends on the path, sum to $\pm3r/2$, which is
impossible because $3r/2>5(r/2-1)$.

M\'a\v{c}ajov\'a and \v{S}koviera~\bothcite{MS21Flow} use the equality
$\Phic=5$ for the Petersen graph to restrict the total flow through
$4$-poles obtained from the Petersen graph, in the proof of their
Theorem~5.1. \Cref{lem:negator,lem:opened-petersen} are
restrictions of this kind for two $5$-poles.

In the rest of this section and in \cref{sec:small} we work in
$\R/14\Z$ and write $\nrm{x}=\nrm{x}_{14}$. In a strict modular
$(14,3)$-flow every edge value has norm greater than three. The
\emph{short representative} of a residue is its representative in
$(-7,7]$, and inequalities between residues and real numbers refer to
short representatives unless we say otherwise. The outward
representatives of an edge are now taken in $[0,14]$; at the two ends
they are $f$ and $14-f$, and the centred values are $f-7$ and $7-f$. On
an edge of a strict flow the centred values have absolute value less
than four.

The two $5$-poles are the negator, also called the dyad, and the triad
of Maz\'ak, Rajn\'ik and \v{S}koviera~\citep[Section~4]{MRS22}. Both are
shown in Figure~\hyperlink{gp:fig:fragments}{1}. We call a copy of either of them a
\emph{fragment}.

\begin{figure}[tb]
\hypertarget{gp:fig:fragments}{}%
\centering
\begin{tikzpicture}[x=.93cm,y=.80cm]
\begin{scope}[shift={(0,0)}]
\draw[wire] (1.240,0.250) -- (2.450,-1.750);
\draw[wire] (2.450,-1.750) -- (0.000,-1.000);
\draw[wire] (0.000,-1.000) -- (-2.450,-1.750);
\draw[wire] (-2.450,-1.750) -- (0.000,2.300);
\draw[wire] (0.000,2.300) -- (1.240,0.250);
\draw[wire] (-2.450,-1.750) -- (-0.800,-1.750);
\draw[wire] (-0.800,-1.750) -- (0.800,-1.750);
\draw[wire] (0.800,-1.750) -- (2.450,-1.750);
\draw[wire] (0.000,-1.000) -- (0.000,-0.180);
\draw[wire] (0.000,-0.180) -- (0.000,0.610);
\draw[wire] (0.000,0.610) -- (0.000,2.300);
\draw[wire] (1.240,0.250) -- (1.800,0.590) node[right] {$ \gamma $};
\draw[wire] (0.800,-1.750) -- (0.800,-2.340) node[below] {$ \alpha $};
\draw[wire] (-0.800,-1.750) -- (-0.800,-2.340) node[below] {$ \beta $};
\draw[wire] (0.000,-0.180) -- (0.720,-0.180) node[above,pos=.63] {$ \beta^{\prime} $};
\draw[wire] (0.000,0.610) -- (-0.780,0.610) node[above,pos=.57] {$ \alpha^{\prime} $};
\fill (0.000,2.300) circle[radius=1.55pt];
\fill (-2.450,-1.750) circle[radius=1.55pt];
\fill (2.450,-1.750) circle[radius=1.55pt];
\fill (0.000,-1.000) circle[radius=1.55pt];
\fill (0.800,-1.750) circle[radius=1.55pt];
\fill (-0.800,-1.750) circle[radius=1.55pt];
\fill (1.240,0.250) circle[radius=1.55pt];
\fill (0.000,0.610) circle[radius=1.55pt];
\fill (0.000,-0.180) circle[radius=1.55pt];
\node at (0,-3.02) {$ \text{triad} $};
\end{scope}
\begin{scope}[shift={(5.2,0)}]
\draw[wire] (-1.660,0.000) -- (-0.940,0.930);
\draw[wire] (-0.940,0.930) -- (0.940,0.930);
\draw[wire] (0.940,0.930) -- (1.660,0.000);
\draw[wire] (-1.660,0.000) -- (-0.940,-0.930);
\draw[wire] (-0.940,-0.930) -- (0.940,-0.930);
\draw[wire] (0.940,-0.930) -- (1.660,0.000);
\draw[wire] (-1.660,0.000) -- (0.000,0.000);
\draw[wire] (0.000,0.000) -- (1.660,0.000);
\draw[wire] (-0.940,0.930) -- (-0.940,1.520) node[above] {$ i $};
\draw[wire] (0.940,0.930) -- (0.940,1.520) node[above] {$ o $};
\draw[wire] (-0.940,-0.930) -- (-0.940,-1.520) node[below] {$ o^{\prime} $};
\draw[wire] (0.940,-0.930) -- (0.940,-1.520) node[below] {$ i^{\prime} $};
\draw[wire] (0.000,0.000) -- (0.000,-0.480) node[right] {$ \delta $};
\fill (-1.660,0.000) circle[radius=1.55pt];
\fill (1.660,0.000) circle[radius=1.55pt];
\fill (-0.940,0.930) circle[radius=1.55pt];
\fill (0.940,0.930) circle[radius=1.55pt];
\fill (-0.940,-0.930) circle[radius=1.55pt];
\fill (0.940,-0.930) circle[radius=1.55pt];
\fill (0.000,0.000) circle[radius=1.55pt];
\node at (0,-3.02) {$ \text{negator} $};
\end{scope}

\end{tikzpicture}
\caption{The two Petersen fragments. In the triad, $\alpha,\alpha'$
come from the severed edge and $\beta,\beta',\gamma$ from the deleted
vertex. In the negator the connectors are $\{i,i'\}$ and $\{o,o'\}$,
and $\delta$ comes from the middle vertex of the deleted path.}
\end{figure}
\ifnum\value{figure}=1\relax\else
  \PackageError{graph-puzzles}{Check references to fig:fragments}{}\fi

\subsection{The Petersen negator}

Let $a_1a_0a_2$ be a path on three vertices in the Petersen graph $G$,
and let $U$ consist of the other seven vertices. The \emph{Petersen
negator} is the $5$-pole $G\langle U\rangle$. For $j=1,2$, the two
dangling edges that come from the edges at $a_j$ form a \emph{connector}
of the negator, as in \citep[Section~4]{MRS22}. The fifth dangling edge
comes from the edge at $a_0$ and is denoted by $\delta$.

The seven vertices of the negator induce a theta graph: two vertices of
degree three joined by two paths of length three and one path of length
two. The dangling edge $\delta$ is at the middle vertex of the short path.
When both long paths are read from the same vertex of degree three,
each connector has one dangling edge at the first internal vertex of one
long path and one at the second internal vertex of the other. To see
this, observe that the six vertices $\{i,4\},\{i,5\}$ with
$i\in\{1,2,3\}$ form a hexagon. For each $i$ the vertices $\{i,4\}$ and
$\{i,5\}$ are opposite on the hexagon, and their common neighbour is
the two-element subset of $\{1,2,3\}$ that omits $i$. These three common
neighbours are the neighbours of $\{4,5\}$. Deleting $a_0=\{4,5\}$ and
two of its neighbours leaves the hexagon and one vertex joined to two
opposite vertices of it, with the connectors as described.

\begin{lemma}\label{lem:negator}
Consider a strict modular $(14,3)$-flow on a Petersen negator. Let $x$
be the sum of its values on one connector, directed into the negator,
and let $y$ be the sum of its values on the other connector, directed
out of the negator. With $d(x)=\max\{0,3-\nrm{x}\}$, we have
\begin{equation}\label{eq:negator-deficit}
 \nrm{x-y}>3,\qquad d(x)+d(y)>1 .
\end{equation}
Moreover, every residue $u$ with $\nrm{u-x}>3$ and $\nrm{u-y}>3$
satisfies $\nrm{u}>1$.
\end{lemma}

\begin{proof}
We extend the flow to the Petersen graph and repeat the cut argument for
\cref{lem:petersen-flow}. Since the outward values on the five dangling
edges sum to zero, the outward value on $\delta$ is $x-y$, and the first
inequality holds because the flow is strict. Now restore the path
$a_1a_0a_2$, with $a_1$ at the first connector. Conservation at $a_1$
and at $a_2$ determines the values on the two restored edges: the value
from $a_0$ to $a_1$ is $x$ and the value from $a_2$ to $a_0$ is $y$.
Conservation at $a_0$ then follows by summing the equations at all other
vertices. For each of the two restored edges choose outward
representatives in $[0,14]$ that sum to $14$. Every vertex is incident
with an edge of the negator, whose outward representatives lie in
$(3,11)$, so the three outward representatives at each vertex sum to
$14$ or $28$. The centred values therefore sum to $\pm7$ at each vertex,
with five vertices of each sign. By \cref{lem:petersen-bisection}, three
vertices of the same sign form a path, and the centred values on the
five edges leaving this path sum to $\pm21$. A restored edge with value
$x$ has centred values of absolute value $7-\nrm{x}\le4+d(x)$, and
similarly for $y$. All other edges have centred values of absolute value
less than four, and at least three of the five edges are of this kind.
Hence $21<20+d(x)+d(y)$.

For the last assertion, suppose that $\nrm{u}\le1$. The distances from
$u$ give $\nrm{x}>2$ and $\nrm{y}>2$, so $d(x)<1$ and $d(y)<1$, and the
second inequality in \eqref{eq:negator-deficit} forces $\nrm{x}<3$ and
$\nrm{y}<3$. Then $u\ne0$. A residue of norm between two and three whose
short representative has the sign of $u$ lies within distance three of
$u$, so the short representatives of $x$ and $y$ both have the sign
opposite to $u$. Their difference then has norm less than one,
contradicting $\nrm{x-y}>3$.
\end{proof}

\subsection{The triad}

Let $p$ be a vertex of the Petersen graph and let $xy$ be an edge whose
ends are not adjacent to $p$. The \emph{triad} is the $5$-pole obtained
from the Petersen graph by deleting $p$ and severing $xy$. In
Figure~\hyperlink{gp:fig:fragments}{1}, $\alpha$ and $\alpha'$ are the dangling edges at
$x$ and $y$ that come from $xy$. The other three dangling edges come
from the edges at $p$: the edge $\beta$ is at the common neighbour of
$p$ and $x$, the edge $\beta'$ is at the common neighbour of $p$ and
$y$, and $\gamma$ is at the third neighbour of $p$.

\begin{lemma}\label{lem:opened-petersen}
In a strict modular $(14,3)$-flow on the triad, let $t$ be the
sum of the values on $\alpha$ and $\alpha'$, directed into the triad.
Then $\nrm{t}>1$. Moreover, let $w$ be the common neighbour of $p$ and
$x$ or the common neighbour of $p$ and $y$, and let $f_w\in(3,11)$ be the
outward representative at $w$ of the dangling edge that comes from $wp$.
If the short representative of $t$ satisfies $1<t<2$, then $f_w$ does not
satisfy
\begin{equation}\label{eq:opened-interval}
 t+2\le f_w\le6 .
\end{equation}
\end{lemma}

\begin{proof}
We may assume that the short representative of $t$ satisfies $0\le t<2$:
this holds in the second assertion, and for the first assertion we
suppose $\nrm{t}\le1$ and negate the flow if necessary. We complete the
flow to an assignment on the Petersen graph in two ways and apply the
cut argument to both.

The outward representatives on $\alpha$ and $\alpha'$ lie in $(3,11)$
and are congruent to $-t$ in sum, so they sum to $14-t$. The other three
outward representatives sum to $14+t$ or to $28+t$. Restore $p$ and its
three edges, keeping the outward representative at each neighbour of
$p$ and giving the edge the complementary representative at $p$. Restore
$xy$ in one of two ways. In the first, the outward representative at
$x$ is kept and the one at $y$ is increased by $t$. In the second, the
one at $y$ is kept and the one at $x$ is increased by $t$. In both
cases the two representatives of $xy$ sum to $14$, and both lie in
$(3,11)$ because one of them is unchanged.

Call the two assignments the \emph{completions}. In each completion the
centred values at a vertex $v$ sum to $7\sigma(v)$ with
$\sigma(v)\in\{-1,1\}$, except for a correction $-t$ at $p$ and a
correction $+t$ at the end of $xy$ whose representative was increased.
At a vertex of the triad, $7\sigma(v)$ is the sum for the original flow.
At $p$ the outward representatives sum to $28-t$ or to $14-t$, which
gives the correction $-t$ and shows that $\sigma(p)$ is the same in both
completions. The centred values of every edge cancel and the two
corrections cancel, so five vertices have $\sigma=1$ and five have
$\sigma=-1$.

By \cref{lem:petersen-bisection} some three vertices with the same value
of $\sigma$ form a path. For any such path let $U$ be its vertex set if
$\sigma=1$ on it, and the complement of its vertex set if $\sigma=-1$ on
it. In both cases the numbers $7\sigma(v)$ with $v\in U$ sum to $21$, and
five edges leave $U$. In both completions the centred values of these
edges have absolute value less than four, so their sum at the ends in
$U$ is less than $20$. This sum equals $21$ plus the corrections at
vertices of $U$. As $t\ge0$, the correction $-t$ occurs in $U$ and the
correction $+t$ does not, in both completions, and $21-t<20$. Hence
$t>1$, which proves the first assertion, and moreover
\[
 p\in U\qquad\text{and}\qquad x,y\notin U
\]
for every such set $U$.

Now let $1<t<2$ and suppose that \eqref{eq:opened-interval} holds. In
the original flow the outward representatives at $w$ sum to less than
$28$, since $f_w\le6$ and the other two are below $11$. Thus
$\sigma(w)=-1$. Suppose that some set $U$ as above does not contain $w$.
The edge $pw$ leaves $U$, and its centred value at $p$ is $7-f_w$. The
other four edges leaving $U$ contribute less than $16$, so the sum over
the five edges is less than $23-f_w\le21-t$ in either completion,
whereas it equals $21-t$.
Therefore every such $U$ contains $w$. A path with $\sigma=1$ would be
such a set $U$ containing the vertex $w$ with $\sigma(w)=-1$, so there
is none. By \cref{lem:petersen-bisection} there is a path on three
vertices with $\sigma=-1$, and it contains $x$ and $y$ because they lie
outside the corresponding set $U$. Hence $\sigma(x)=\sigma(y)=-1$. The
vertex $w$ is adjacent to $x$ or to $y$, so $x,y,w$ are also the
vertices of a path with $\sigma=-1$. The set $U$ for this path is the
complement of $\{x,y,w\}$ and does not contain $w$, a contradiction.
\end{proof}

\section{A snark of order 184}\label{sec:small}

In this section we construct the snark $G_{184}$ and the graphs $H_m$
used in the proof of \cref{thm:main}.

\subsection{The 5-pole}\label{sec:five-pole}

The cubic $5$-pole $L$ is shown in Figure~\hyperlink{gp:fig:five-pole}{2}. Each rectangle
stands for a fragment: $T_1$, $T_2$ and $T_3$ are triads, and $N_1$,
$N_2$, $N_3$ and $N_4$ are negators. The marks at a rectangle name the
dangling edges of the fragment as in Figure~\hyperlink{gp:fig:fragments}{1}. Besides the
fragments, $L$ has the six vertices $a,b,c,x,y,w$, so its order is
$3\cdot9+4\cdot7+6=61$. Two dangling edges of $L$, marked $\mathrm{in}$
and $\mathrm{in}'$, form its \emph{input pair}, and two, marked
$\mathrm{out}$ and $\mathrm{out}'$, form its \emph{output pair}. The
fifth dangling edge, marked $\mathrm{spoke}$, is at $c$. The five
dangling edges are at five pairwise nonadjacent vertices.

\begin{figure*}[tb]
\hypertarget{gp:fig:five-pole}{}%
\centering
\begin{tikzpicture}[x=1.02cm,y=1cm]
\node[fragment] at (4.700,0.000) {$ T_2 $};
\node[fragment] at (2.350,0.000) {$ T_1 $};
\node[fragment] at (9.400,0.000) {$ T_3 $};
\node[fragment] at (3.500,-1.680) {$ N_3 $};
\node[fragment] at (0.000,0.000) {$ N_1 $};
\node[fragment] at (7.100,-4.120) {$ N_4 $};
\node[fragment] at (7.050,0.000) {$ N_2 $};
\draw[wire] (1.660,0.217) -- (0.690,0.217);
\draw[wire] (1.660,-0.217) -- (0.690,-0.217);
\draw[wire] (3.040,0.217) -- (4.010,0.217);
\draw[wire] (3.040,-0.217) -- (4.010,-0.217);
\draw[wire] (5.390,0.217) -- (6.360,0.217);
\draw[wire] (5.390,-0.217) -- (6.360,-0.217);
\draw[wire] (7.740,0.217) -- (8.710,0.217);
\draw[wire] (7.740,-0.217) -- (8.710,-0.217);
\draw[wire] (0.000,0.460) -- (0.000,1.620);
\draw[wire] (9.750,0.460) -- (4.900,2.600);
\draw[wire] (8.300,3.160) .. controls (12.100,3.150) and (12.200,-3.700) .. (7.790,-3.903);
\draw[wire] (4.900,2.600) -- (8.300,3.160);
\draw[wire] (4.900,2.600) -- (0.000,1.620);
\draw[wire] (3.160,-1.220) -- (2.350,-0.460);
\draw[wire] (3.840,-1.220) -- (4.700,-0.460);
\draw[wire] (4.700,-3.230) -- (3.850,-2.140);
\draw[wire] (6.410,-4.337) .. controls (4.400,-4.560) and (2.950,-3.550) .. (3.150,-2.140);
\draw[wire] (6.410,-3.903) -- (4.700,-3.230);
\draw[wire] (4.190,-1.897) -- (5.820,-1.930);
\draw[wire] (4.700,-3.230) -- (5.820,-1.930);
\draw[wire] (5.820,-1.930) -- (8.220,-1.280);
\draw[wire] (8.220,-1.280) -- (7.050,-0.460);
\draw[wire] (8.220,-1.280) -- (9.370,-0.460);
\draw[wire] (9.810,-0.460) -- (7.100,-3.660);
\draw[wire] (-0.690,0.217) -- (-1.470,0.217) node[left] {$ \mathrm{out} $};
\draw[wire] (-0.690,-0.217) -- (-1.470,-0.217) node[left] {$ \mathrm{out}^{\prime} $};
\draw[wire] (8.300,3.160) -- (9.500,3.660) node[right] {$ \mathrm{in} $};
\draw[wire] (7.790,-4.337) -- (9.350,-4.337) node[right] {$ \mathrm{in}^{\prime} $};
\draw[wire] (0.000,1.620) -- (-1.310,1.620) node[above left] {$ \mathrm{spoke} $};
\node[above left,inner sep=3.5pt] at (8.300,3.160) {$ a $};
\fill (8.300,3.160) circle[radius=1.6pt];
\node[above,inner sep=3.5pt] at (4.900,2.600) {$ b $};
\fill (4.900,2.600) circle[radius=1.6pt];
\node[above,inner sep=3.5pt] at (0.000,1.620) {$ c $};
\fill (0.000,1.620) circle[radius=1.6pt];
\node[below,inner sep=3.5pt] at (4.700,-3.230) {$ x $};
\fill (4.700,-3.230) circle[radius=1.6pt];
\node[above,inner sep=3.5pt] at (5.820,-1.930) {$ y $};
\fill (5.820,-1.930) circle[radius=1.6pt];
\node[below left,inner sep=3.5pt] at (8.220,-1.280) {$ w $};
\fill (8.220,-1.280) circle[radius=1.6pt];
\node[socket,anchor=east] at (0.690,0.217) {$ i $};
\node[socket,anchor=east] at (0.690,-0.217) {$ i^{\prime} $};
\node[socket,anchor=west] at (-0.690,0.217) {$ o $};
\node[socket,anchor=west] at (-0.690,-0.217) {$ o^{\prime} $};
\node[socket,anchor=north] at (0.000,0.460) {$ \delta $};
\node[socket,anchor=west] at (1.660,0.217) {$ \alpha $};
\node[socket,anchor=west] at (1.660,-0.217) {$ \alpha^{\prime} $};
\node[socket,anchor=east] at (3.040,0.217) {$ \beta $};
\node[socket,anchor=east] at (3.040,-0.217) {$ \beta^{\prime} $};
\node[socket,anchor=south] at (2.350,-0.460) {$ \gamma $};
\node[socket,anchor=east] at (5.390,0.217) {$ \alpha $};
\node[socket,anchor=east] at (5.390,-0.217) {$ \alpha^{\prime} $};
\node[socket,anchor=west] at (4.010,0.217) {$ \beta^{\prime} $};
\node[socket,anchor=west] at (4.010,-0.217) {$ \gamma $};
\node[socket,anchor=south] at (4.700,-0.460) {$ \beta $};
\node[socket,anchor=west] at (6.360,0.217) {$ i $};
\node[socket,anchor=west] at (6.360,-0.217) {$ i^{\prime} $};
\node[socket,anchor=east] at (7.740,0.217) {$ o $};
\node[socket,anchor=east] at (7.740,-0.217) {$ o^{\prime} $};
\node[socket,anchor=south] at (7.050,-0.460) {$ \delta $};
\node[socket,anchor=west] at (8.710,0.217) {$ \alpha $};
\node[socket,anchor=west] at (8.710,-0.217) {$ \alpha^{\prime} $};
\node[socket,anchor=north] at (9.750,0.460) {$ \beta^{\prime} $};
\node[socket,anchor=south] at (9.370,-0.460) {$ \beta $};
\node[socket,anchor=south] at (9.810,-0.460) {$ \gamma $};
\node[socket,anchor=north] at (3.840,-1.220) {$ o $};
\node[socket,anchor=north] at (3.160,-1.220) {$ o^{\prime} $};
\node[socket,anchor=south] at (3.850,-2.140) {$ i $};
\node[socket,anchor=south] at (3.150,-2.140) {$ i^{\prime} $};
\node[socket,anchor=east] at (4.190,-1.897) {$ \delta $};
\node[socket,anchor=east] at (7.790,-3.903) {$ i $};
\node[socket,anchor=east] at (7.790,-4.337) {$ i^{\prime} $};
\node[socket,anchor=west] at (6.410,-4.337) {$ o $};
\node[socket,anchor=west] at (6.410,-3.903) {$ o^{\prime} $};
\node[socket,anchor=north] at (7.100,-3.660) {$ \delta $};
\node[above,font=\small] at (1.175,.28) {$ v $};
\node[above,font=\small] at (5.875,.28) {$ k $};
\node[above,font=\small] at (8.225,.28) {$ t $};
\end{tikzpicture}
\caption{The $5$-pole $L$. Each $T_i$ is a triad and each $N_i$ is a
negator, as in Figure~\protect\hyperlink{gp:fig:fragments}{1}, with the dangling
edges matched according to their marks. The solid dots are the six
vertices outside the fragments. The letters $v,k,t$ denote sums used in
the proof of \cref{lem:five-pole-transfer}.}
\end{figure*}
\ifnum\value{figure}=2\relax\else
  \PackageError{graph-puzzles}{Check references to fig:five-pole}{}\fi

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:five-pole-transfer}
In a strict modular $(14,3)$-flow on $L$, take on each edge of the input
pair the representative in $(3,11)$ of the value directed into $L$, and
let $h$ be the sum of these two representatives minus $14$. Take on each
edge of the output pair the representative in $(3,11)$ of the value
directed out of $L$, and let $l$ be the sum of these two representatives
minus $14$. Then $h$ and $l$ lie in $(-8,8)$. If $|h|<4$, then $|l|<3$.
\end{lemma}

\begin{proof}
The first assertion is immediate. For the second, suppose that $|h|<4$
and $|l|\ge3$. The numbers $h$ and $l$ represent the sum of the values
entering on the input pair and the sum of the values leaving on the
output pair, and $\nrm{l}\ge3$ because $|l|<8$. We follow the flow
through $L$ in Figure~\hyperlink{gp:fig:five-pole}{2}. Sums on connectors are residues,
and we compare them through their short representatives.

\narrowmeasure
Let $v$ be the sum of the values on the two edges from $T_1$ to $N_1$. At
the negator $N_1$, the other connector carries $l$ with $d(l)=0$, so
\eqref{eq:negator-deficit} gives $\nrm{v}<2$. \Cref{lem:opened-petersen}
applied to $T_1$ gives $\nrm{v}>1$. Negating the flow if necessary, we
assume $1<v<2$; the hypotheses on $h$ and $l$ are unchanged by
negation.

The outward values on the dangling edges of $L$ sum to zero, so the
dangling edge at $c$ carries $h-l$ away from $c$. The edge from $N_1$ to
$c$ carries $v-l$, hence the edge from $b$ to $c$ carries $h-v$. This
value lies in $(-6,3)$ and has norm greater than three, so
\[
 -4<h<-1 .
\]

\adaptivemeasure
Let $s$ be the sum entering $N_4$ on its connector $\{i,i'\}$, and $S$
the sum leaving $N_4$ on its connector $\{o,o'\}$. One edge of the input
pair enters $N_4$ directly and the other reaches $N_4$ through $a$. Hence
the edge from $b$ to $a$ carries $s-h$, and the edge from $T_3$ to $b$
carries $s-v$. If $\nrm{s}<3$, then $\nrm{s-v}>3$ forces $s<v-3<-1$,
and $s-h$ lies in $(-2,3)$, which is impossible for an edge value.
Thus $\nrm{s}\ge3$, and \eqref{eq:negator-deficit} at $N_4$ gives
$\nrm{S}<2$.

Next consider the path $x,y,w$. Let $R$ be the sum entering $N_3$ on its
connector $\{i,i'\}$, whose edges come from $x$ and from $N_4$, and let
$q$ be the sum leaving $N_3$ on its connector $\{o,o'\}$, whose edges go
to $T_2$ and to $T_1$. The three edges at $y$ carry
\begin{equation}\label{eq:g184-three-values}
 \begin{tikzpicture}[x=1cm,y=.82cm,baseline=(y.base),>=Stealth]
 \node (x) at (-2,0) {$x$};
 \node (y) at (0,0) {$y$};
 \node (w) at (2,0) {$w$};
 \node (D) at (0,1.52) {$N_3$};
 \draw[wire,->] (x)--node[above] {$S-R$} (y);
 \draw[wire,->] (D)--node[right,pos=.28] {$R-q$} (y);
 \draw[wire,->] (y)--node[above] {$S-q$} (w);
 \end{tikzpicture}
\end{equation}
Thus $\nrm{S-R}>3$ and $\nrm{S-q}>3$, and \cref{lem:negator} at $N_3$
gives $\nrm{S}>1$.

Let $k$ be the sum on the two edges from $T_2$ to $N_2$, and $t$ the sum on
the two edges from $N_2$ to $T_3$. Conservation on $T_1\cup T_2$ gives $q=k+v$.
The edge from $w$ to $N_2$ carries $t-k$. With $u=S-v$, the three edges
at $w$ carry
\[
 \begin{tikzpicture}[x=1cm,y=.82cm,baseline=(w.base),>=Stealth]
 \node (y) at (-2,0) {$y$};
 \node (w) at (0,0) {$w$};
 \node (W) at (2,.58) {$N_2$};
 \node (G) at (2,-.58) {$T_3$};
 \draw[wire,->] (y)--node[above] {$u-k$} (w);
 \draw[wire,->] (w)--node[above] {$t-k$} (W);
 \draw[wire,->] (w)--node[below] {$u-t$} (G);
 \end{tikzpicture}
\]
Thus \cref{lem:negator} at $N_2$ gives $\nrm{u}>1$. Since $1<v<2$ and
$1<\nrm{S}<2$, a positive $S$ would give $\nrm{u}<1$. Hence $S=-Y$ with
$1<Y<2$, and $u=-Y'$ with
\[
 2<Y'=Y+v<4 .
\]

Both $k$ and $t$ have norm greater than one, by
\cref{lem:opened-petersen} at $T_2$ and at $T_3$. If both norms were less
than three, the short representatives of $k$ and $t$ would have
opposite signs because $\nrm{t-k}>3$, and the negative one would be
within distance three of $-Y'$, contrary to the values at $w$. Hence one
of the two norms is at least three, and \eqref{eq:negator-deficit} at
$N_2$ shows that the other is less than two. The short representative of
this other sum is positive, because a number in $(-2,-1)$ is within
distance three of $-Y'$. Two cases remain.

Suppose first that $1<k<2$. Then $2<q=k+v<4$. If $q<3$, then $d(q)<1$,
so \eqref{eq:negator-deficit} at $N_3$ gives $\nrm{R}<3$; now
$\nrm{R-q}>3$ forces $R<0$, and therefore $\nrm{S-R}<3$. If $q\ge3$,
then $d(q)=0$ and \eqref{eq:negator-deficit} gives $\nrm{R}<2$; now
$\nrm{S-R}>3$ forces $R>3-Y>1$, and therefore $0<q-R<3$. Both
conclusions contradict \eqref{eq:g184-three-values}.

Suppose finally that $1<t<2$. The edge from $T_3$ to $w$ carries $t+Y'$,
a number strictly between $t+2$ and $6$. This edge comes from the
dangling edge $\beta$ of the triad $T_3$, which is at the common neighbour
of the deleted vertex and one end of the severed edge, and $t$ is the
sum entering $T_3$ on $\alpha$ and $\alpha'$. This contradicts
\cref{lem:opened-petersen}, since \eqref{eq:opened-interval} holds.
\end{proof}

\subsection{Joining copies of the 5-pole}\label{sec:closure}

Let $m\ge3$, and take $m$ copies of $L$ in cyclic order. Join the output
pair of each copy to the input pair of the next copy, the edge
$\mathrm{out}$ to the edge $\mathrm{in}$ and the edge $\mathrm{out}'$ to
the edge $\mathrm{in}'$. Add a vertex $z$ and attach to it the fifth
dangling edge of every copy. The resulting graph is denoted by $H_m$,
and $G_{184}=H_3$. The graph $H_m$ is connected and simple, the vertex
$z$ has degree $m$, and all other vertices have degree three.
Figure~\hyperlink{gp:fig:closures}{3} shows $H_3$ and $H_5$ with each copy of $L$
contracted to a vertex.

\begin{figure}[tb]
\hypertarget{gp:fig:closures}{}%
\centering
\begin{tikzpicture}[
  piece/.style={circle,draw,fill=white,minimum size=6.5mm,inner sep=0pt},
  hub/.style={circle,fill=black,inner sep=1.3pt,label={[label distance=1.6pt,inner sep=0pt]128:$z$}},
  pairjoin/.style={double distance=1.55pt},
  every node/.style={font=\small}
]
\begin{scope}
  \node[hub] (zthree) at (0,0) {};
  \foreach \i in {0,1,2}{
    \node[piece] (a\i) at ({90+120*\i}:1.45) {$L$};
    \draw (zthree) -- (a\i);
  }
  \foreach \i/\j in {0/1,1/2,2/0}{\draw[pairjoin] (a\i) -- (a\j);}
  \node at (0,-1.75) {$H_3$};
\end{scope}
\begin{scope}[xshift=4.35cm]
  \node[hub] (zfive) at (0,0) {};
  \foreach \i in {0,1,2,3,4}{
    \node[piece] (b\i) at ({90+72*\i}:1.45) {$L$};
    \draw (zfive) -- (b\i);
  }
  \foreach \i/\j in {0/1,1/2,2/3,3/4,4/0}{\draw[pairjoin] (b\i) -- (b\j);}
  \node at (0,-1.75) {$H_5$};
\end{scope}
\end{tikzpicture}
\caption{The graphs obtained by contracting each copy of $L$ in $H_3$
and $H_5$. The two edges at each join come from the two dangling edges
in each of the joined pairs.}
\end{figure}
\ifnum\value{figure}=3\relax\else
  \PackageError{graph-puzzles}{Check references to fig:closures}{}\fi

The next proof is a parity argument around an odd cycle, of the kind
used in \citep[Corollary~19]{EMT16} and in the wheel construction that
Goedgebeur, Mattiolo and Mazzuoccolo~\bothcite[-2.6cm]{GMM21} describe in their
Section~3.3. Here the two alternating states are the signs of the sums
on the pairs that join consecutive copies of $L$.

\begin{lemma}\label{lem:seed-flow}
If $m$ is odd, then $H_m$ has no strict modular $(14,3)$-flow.
\end{lemma}

\begin{proof}
Suppose that $H_m$ has a strict modular $(14,3)$-flow. For the $j$th
copy of $L$, with $j$ taken modulo $m$, let $h_j$ and $l_j$ be the
numbers defined in \cref{lem:five-pole-transfer}. Each joining edge has
the same value directed out of one copy and into the next, so
$h_j=l_{j-1}$. The edge from the $j$th copy to $z$ therefore carries
$l_{j-1}-l_j$, and consecutive numbers $l_{j-1},l_j$ are at distance
greater than three as residues.

If $|l_j|\ge4$ for every $j$, then every $l_j$ has a representative in
$[4,10]$. Two points of $[4,7]$ are at distance at most three, and so
are two points of $[7,10]$. Consecutive representatives therefore lie
alternately in $[4,7)$ and in $(7,10]$, which is impossible around an
odd cycle. Hence $|l_j|<4$ for some $j$. Since $h_{j+1}=l_j$,
\cref{lem:five-pole-transfer} gives $|l_{j+1}|<3$, and going once around
the cycle gives $|l_j|<3$ for every $j$. Consecutive numbers now differ
by more than three in absolute value, so they have opposite signs. This
is again impossible around an odd cycle.
\end{proof}

\begin{lemma}\label{lem:seed-cuts}
The graph $G_{184}$ has girth $5$ and cyclic edge-connectivity $5$.
For $m\ge5$, every vertex set $U$ of $H_m$ with $z\notin U$ for which
$H_m[U]$ contains a cycle has boundary of size at least five.
\end{lemma}

\begin{proof}
By \cref{lem:five-pole-cuts}, the $5$-pole $L$ satisfies the cut
condition \eqref{eq:cycle-boundary}. Consider a partition of $V(H_m)$
into two sides with at most four edges between them. We first move
every copy of $L$ to one side, and then examine what was moved.

Suppose that both sides meet a copy of $L$, and let $s$ be the number of
edges of that copy between the two sides. We claim that the vertices of
this copy on one of the sides can be moved to the other side without
increasing the number of edges between the sides. If $s\ge3$, one of the
two parts of the copy is incident with at most two of its five dangling
edges, and moving this part removes $s$ edges and adds at most two. Let
$s\le2$. The boundaries in $L$ of the two parts have $2s+5<10$ edges in
total, so one part has boundary of size at most four and induces a
forest, by \eqref{eq:cycle-boundary}. If this forest has $n$ vertices
and $c$ components and is incident with $j$ dangling edges, then
$s+j=n+2c$ by \eqref{eq:forest}. Since $j\le n$ and $c\ge1$, this gives
$s=2$, $c=1$ and $j=n$: the part is a tree, and each of its vertices is
incident with a dangling edge. These vertices are pairwise nonadjacent
in $L$, so the part is a single vertex, and moving it removes two edges
and adds at most one.

After these moves no copy of $L$ meets both sides, and at most four
edges still run between the sides. Contract the copies as in
Figure~\hyperlink{gp:fig:closures}{3}. A partition that separates two contracted copies
has at least two pairs of joining edges and at least one edge at $z$
between its sides, hence at least five edges. Thus all copies lie on one
side, and for $m\ge5$ the vertex $z$ lies on the same side, since $m$
edges join it to the copies.

Return to the original partition. Its other side, which we call the
\emph{small side}, consists of the parts that were moved and possibly of
$z$; for $m\ge5$ it does not contain $z$. Since each copy that meets
both sides has at least two of its edges between the sides, the small
side meets at most two copies. If it meets two, then $s=2$ for both, and
the small side consists of one vertex in each of these copies, incident
with a dangling edge, and possibly $z$. These at most three vertices do
not induce a cycle: a cycle would be a triangle through $z$, and the
neighbours of $z$ are pairwise nonadjacent.
If the small side meets one copy, every cycle in it lies in that copy,
since only one edge joins $z$ to the copy. A part of a copy that
contains a cycle has boundary of size at least five in $L$, and adding
$z$ to it does not decrease the boundary in $H_m$, because at most one
of the $m\ge3$ neighbours of $z$ lies in the part. As at most four edges
leave the small side, it contains no cycle.

Both assertions on cuts follow. For $m\ge5$, a set $U$ with $z\notin U$
and at most four edges in its boundary is the small side of the
partition $\{U,V(H_m)\setminus U\}$, so $H_m[U]$ contains no cycle. For
$m=3$, no partition with at most four edges between its sides has a
cycle on both sides, so $G_{184}$ is cyclically $5$-edge-connected.

In the negator $N_1$, the path of length two of the theta graph and
either path of length three form a $5$-cycle. Five edges leave this
cycle, and another copy of $L$ contains a cycle, so $G_{184}$ has a
cyclic edge cut of size five. A cycle of length three or four in
$G_{184}$ would have at most four edges leaving it, and the other
vertices would induce a graph with a cycle, since a forest on at least
$180$ vertices has more than four edges in its boundary by
\eqref{eq:forest}. This would be a cyclic edge cut of size at most four.
Thus the girth is five.
\end{proof}

\begin{proposition}\label{prop:g184}
The graph $G_{184}$ is a strong snark with circular flow number $14/3$.
\end{proposition}

\begin{proof}
\Cref{sec:g184-flow} exhibits a modular $(14,3)$-flow on $G_{184}$, and
by \cref{lem:seed-flow} there is no strict one. Hence
$\Phic(G_{184})=14/3$ by \cref{cor:criterion}. In particular $G_{184}$
has no $3$-edge-colouring, by \cref{lem:colouring}. The girth and the
cyclic edge-connectivity are given by \cref{lem:seed-cuts}, so $G_{184}$
is a snark.

It remains to show that $G_{184}$ is strong. In one copy of $L$,
consider the $7$-pole induced by the vertices of the triads $T_2$ and
$T_3$ and of the negator $N_2$. It has $25$ vertices, and it is the
$7$-pole of \citep[Section~6, Figure~17]{MRS22}. Identify the three
colours with the nonzero elements of $\Z_2^2$. In every
$3$-edge-colouring of a negator the colours on one of the two connectors
sum to zero \citep[Section~5.1]{MRS22}, and in every $3$-edge-colouring
of a triad the colours on $\alpha$ and $\alpha'$ have a nonzero sum
\citep[Section~5.2]{MRS22}. Each connector of $N_2$ is joined to the
pair $\alpha,\alpha'$ of $T_2$ or of $T_3$, so the $7$-pole has no
$3$-edge-colouring. The three copies of $L$ in $G_{184}$ give three such
$7$-poles on pairwise disjoint vertex sets, and $G_{184}$ is strong by
\cref{lem:strong}.
\end{proof}

\section{Multigraphs with a prescribed circular flow number}\label{sec:descent}

Throughout this section $p$ and $q$ are integers with $p>4q>0$. We
consider pairs $(H,X)$ in which $H$ is a connected loopless multigraph
and $X$ is a nonempty set of vertices of $H$, called
\emph{distinguished}, such that every vertex outside $X$ has degree
three and the vertices outside $X$ induce a simple graph. The pair
$(H,X)$ satisfies the \emph{cut conditions} if the following hold.
\begin{enumerate}
\item Every cut separating two vertices of $X$ has size at least
five.\label{item:distinguished-cut}
\item Every vertex set $U$ disjoint from $X$ for which $H[U]$ contains a
cycle has boundary of size at least five.\label{item:ordinary-cut}
\end{enumerate}
The vertices of $X$ will be replaced by cubic multipoles in
\cref{sec:cubic}, and the two conditions will make the resulting cubic
graphs cyclically $5$-edge-connected.

\begin{theorem}\label{thm:descent}
Let $(H,X)$ satisfy the cut conditions, and suppose that $H$ has no
strict modular $(p,q)$-flow. Then there is a pair $(H',X')$ satisfying
the cut conditions such that $H'$ has a modular $(p,q)$-flow and no
strict modular $(p,q)$-flow.
\end{theorem}

By \cref{cor:criterion}, the multigraph $H'$ has circular flow number
$p/q$. The proof combines copies of a two-terminal multigraph in series
and in parallel. Pan and Zhu use such compositions, with closed bounds,
to construct graphs with a prescribed circular flow
number~\citep[Lemma~3.5]{PZ03}. For open bounds, flows
between two terminals are studied by Esperet, Mazzuoccolo and
Tarsi~\citep[Lemma~14 and Proposition~16]{EMT16}.

\begin{proof}
Contracting edges of $H$ one at a time, we
find a two-terminal multigraph $N$ and an integer $b$ with
$1\le b\le q$ that bounds the norms of the flow values between the
terminals of $N$, taken over the flows whose edge values all have
representatives in $(q,p-q)$. If $b=q$, the multigraph before the contraction is
the required $H'$. If $b<q$, we replace $N$ by a composition of copies
of $N$ with a smaller value of $b$, and repeat this until $b$ divides
$q$. Then $q/b$ copies of $N$ in parallel, together with one edge
between the terminals, form $H'$.

\textit{Flows between two terminals.}
Let $N$ be a connected multigraph with two terminals. The
\emph{short representative} of a residue modulo $p$ is its
representative in $(-p/2,p/2]$. A flow between the terminals with
modulus $p$ satisfies the \emph{strict bounds} if every edge value has a
representative in $(q,p-q)$. Let
$S(N)\subseteq\R/p\Z$ be the set of flow values between the terminals
taken over all flows that satisfy the strict bounds. Negating a flow shows that $S(N)=-S(N)$,
and changing the values along a path between the terminals by a small
amount shows that $S(N)$ is open. If $S(N)\ne\emptyset$, let
\[
 b(N)=\max_{x\in\overline{S(N)}}\|x\|_p .
\]
Then $b(N)>0$, and by compactness the maximum is attained by the value
of a flow whose edge values have representatives in $[q,p-q]$. If
$b(N)<p/2$, every element of $S(N)$ has norm less than $b(N)$, because
$S(N)$ is open.

We claim that $b(N)$ is an integer whenever $b(N)<p/2$. This is the
analogue of \citep[Lemma~14]{EMT16} for the bounds $q$ and $p-q$. Add to
$N$ an edge $e_0$ joining the terminals. A flow on $N$ between the
terminals with value $x$ becomes a modular flow on the enlarged
multigraph when $e_0$ carries $x$ back. Choose a real representative in
$[q,p-q]$ on every edge of $N$ and in $[0,p]$ on $e_0$. The resulting
real assignment has a divergence in $p\Z$ at every vertex, and only
finitely many divergence vectors occur. For each of them, the real
assignments with these bounds and this divergence vector form a
polytope, and by \cref{lem:integral-bounds} the minimum and the maximum
of the coordinate of $e_0$ on it are integers. If the polytope contains
a point $y$ whose coordinates on the edges of $N$ lie in $(q,p-q)$, then
every point $y'$ of the polytope is the limit of the points
$(1-\varepsilon)y'+\varepsilon y$, which have the same property.
Hence $\overline{S(N)}$ is the union of the images in $\R/p\Z$ of
finitely many closed intervals with integer ends. Since $b(N)<p/2$,
none of these intervals contains $p/2$, so the norm is monotone on each
of them and $b(N)$ is the norm of an integer.

\textit{Contraction.}
To \emph{contract} an edge $e$ is to identify its two ends and to delete
$e$ together with all edges parallel to $e$. Choose $x_0\in X$. Contract
an edge at $x_0$, then an edge at the new vertex, and continue until one
vertex remains; at each stage the vertex produced by the contraction
replaces the two ends of the contracted edge in the distinguished set.
Every pair in this sequence satisfies the cut conditions. Indeed, the
vertices that remain outside the distinguished set retain their degrees
and induce the same simple graph as in $H$. Every cut of a contracted
multigraph lifts to a cut of $H$ with the same edges, and a set disjoint
from the distinguished set has the same boundary as in $H$.

The multigraph on one vertex has a strict modular $(p,q)$-flow, and $H$
has none. Replacing $(H,X)$ by a pair of the sequence, we may therefore
assume that $H$ has no strict modular $(p,q)$-flow while the
multigraph obtained by contracting some edge $e=uv$ with $u\in X$ has
one. Let $N=H-e$, with terminals $u$ and $v$ and with the vertices of
$X\setminus\{u,v\}$ distinguished. A strict flow on the contracted
multigraph, together with the value $p/2$ on the edges of $N$ parallel
to $e$, is a flow on $N$ between $u$ and $v$ with all edge values in
$(q,p-q)$. Thus $S(N)\ne\emptyset$. If some element of $S(N)$ had norm
greater than $q$, the corresponding flow on $N$ and the value on $e$
that restores conservation at $u$ and $v$ would form a strict modular
$(p,q)$-flow on $H$. Hence $b(N)\le q<p/2$, and $b(N)$ is an integer
with $1\le b(N)\le q$. If $b(N)=q$, a flow on $N$ with edge values in
$[q,p-q]$ and value of norm $q$ extends over $e$ to a modular
$(p,q)$-flow on $H$, and $(H',X')=(H,X)$ is as required.

The two-terminal multigraph $N$ has the following three properties, in
which a vertex is called \emph{ordinary} if it is neither a terminal nor
distinguished.
\begin{enumerate}
\item[(a)] It is connected and loopless, and every cut separating the
terminals has size at least two.
\item[(b)] Every cut with both terminals on one side and a
distinguished vertex on the other side has size at least five.
\item[(c)] The ordinary vertices have degree three and induce a simple
graph, and every set $U$ of ordinary vertices for which $N[U]$ contains
a cycle has boundary of size at least five.
\end{enumerate}
To see (a), let $U$ be one side of a cut of $H$ with both sides
nonempty. If the cut separates two vertices of $X$, it has size at
least five. Otherwise we may assume that $U$ is disjoint from $X$, and
$|\bd_H U|\ge5$ if $H[U]$ contains a cycle, while $|\bd_H U|\ge3$ by
\eqref{eq:forest} if $H[U]$ is a forest. Thus every such cut of $H$ has
size at least three, and deleting $e$ leaves a connected multigraph in
which every cut separating $u$ from $v$ has size at least two. For (b)
and (c), observe that a cut of $N$ with $u$ and $v$ on the same side is
a cut of $H$ with the same edges, and that $u\in X$.

\textit{Reducing the bound.}
Now let $N$ be any two-terminal multigraph with properties (a)--(c)
such that $S(N)\ne\emptyset$ and $b=b(N)$ is an integer with
$1\le b<q$. Let $w\ge2$ be the minimum size of a cut separating the
terminals of $N$. We form multigraphs from copies of $N$ and single
edges by identifying terminals. A vertex that arises from such an
identification is declared distinguished unless it is a terminal of the
new multigraph, and the distinguished vertices of the copies remain
distinguished. Property (c) then passes from $N$ to every such
multigraph. Indeed, its ordinary vertices are the ordinary vertices of
the copies, and no edge joins ordinary vertices of different copies.
Hence a cycle in the subgraph induced by a set $U$ of ordinary vertices
lies in one copy, and the boundary in that copy of the part of $U$
inside it is contained in the boundary of $U$.

\begin{figure}[tb]
\hypertarget{gp:fig:four-copy}{}%
\centering
\begin{tikzpicture}[x=1cm,y=.83cm,every node/.style={font=\small}]
  \coordinate (s) at (-2,0);
  \coordinate (u) at (0,1.2);
  \coordinate (v) at (0,-1.2);
  \coordinate (t) at (2,0);
  \draw[wire] (s)--node[above left]{$N$}(u)--node[above right]{$N$}(t)
                 --node[below right]{$N$}(v)--node[below left]{$N$}(s);
  \draw[wire] (u)--(v);
  \foreach \x/\position in {s/left,u/above,v/below,t/right}{
    \fill (\x) circle[radius=1.7pt];
    \node[\position,inner sep=3pt] at (\x) {$\x$};
  }
\end{tikzpicture}
\caption{Four copies of the two-terminal multigraph $N$ and an edge
between their two common vertices $u,v$.}
\end{figure}
\ifnum\value{figure}=4\relax\else
  \PackageError{graph-puzzles}{Check references to fig:four-copy}{}\fi

\textit{Case 1: $q/2<b<q$.}
Take four copies of $N$ with ordered pairs of terminals $(s,u)$,
$(s,v)$, $(u,t)$ and $(v,t)$, and add an edge $uv$, as in
Figure~\hyperlink{gp:fig:four-copy}{4}. The new terminals are $s$ and $t$. Consider a flow
between $s$ and $t$ under the strict bounds. The flow values of the four
copies have short representatives $x_1,x_2,x_3,x_4$ in $(-b,b)$.
Conservation at $u$ and $v$ gives $x_1+x_2\equiv x_3+x_4$ modulo $p$,
and the two sums are equal as real numbers, since both lie in
$(-2b,2b)\subset(-p/2,p/2)$. Let $x$ be their common value, and negate
the flow if necessary so that $x\ge0$. Each $x_i$ lies in $(x-b,b)$, and
the value on $uv$ is represented by $x_1-x_3$, so its norm is less than
$2b-x$. The strict bound on $uv$ gives $x<2b-q$. On the other hand, the
value zero occurs: choose $s_0\in S(N)$ with $q/2<s_0<b$ and take
$(x_1,x_2,x_3,x_4)=(s_0,-s_0,-s_0,s_0)$, so that $uv$ carries a value of
norm $2s_0\in(q,p/2)$. Hence the new multigraph $N'$ has
$S(N')\ne\emptyset$ and
\[
 b(N')\le 2b-q<b .
\]

A cut separating $s$ from $t$ separates the terminals of at least two
copies of $N$, so its size is at least $2w$, and (a) holds for $N'$.
For (b), consider a cut with $s$ and $t$ on one side. If exactly one of
$u,v$ lies on the other side, the cut has at least $2w+1\ge5$ edges; if
both do, it has at least $4w$ edges. If $u$ and $v$ lie on the side of
$s$ and $t$, a distinguished vertex on the other side belongs to a copy
whose two terminals are on the first side, and that copy contributes at
least five edges.

\textit{Case 2: $b\le q/2$.}
Put
\[
 n=\lceil q/b\rceil,\qquad h=nb-q,\qquad 0\le h<b ,
\]
so that $n\ge2$. Write $nN$ for $n$ copies of $N$ in parallel, that is,
with common terminals, and let $D$ be a single edge.

Suppose first that $h=0$. Let $H'$ consist of $nN$ and of $D$ joining
the two common terminals, and let $X'$ consist of the two common
terminals and the distinguished vertices of the copies. A flow on $N$
with edge values in $[q,p-q]$ and value $b$, used on every copy,
together with the value on $D$ that restores conservation, which has
norm $nb=q$, is a modular $(p,q)$-flow on $H'$. Under the strict bounds
the $n$ values of the copies have a sum of norm less than $nb=q$, which
cannot be balanced on $D$. Hence $H'$ has no strict modular
$(p,q)$-flow. A cut of $H'$ separating the two common terminals has
size at least $nw+1\ge5$, and a cut with both of them on one side and a
distinguished vertex on the other has at least five edges in one copy
of $N$, by (b). Together with (a) and (c) this shows that $(H',X')$
satisfies the cut conditions, and the proof is finished in this case.

Suppose now that $h>0$. Let $A$ be the series composition of $nN$ and
$D$. Under the strict bounds the flow value of $A$ is the value on $D$
and the sum of the values of the $n$ copies, so its norm lies in
$(q,nb)$; here $nb=q+h<p/2$. Such values exist: let all $n$ copies
carry the same value $s_0\in S(N)$ with $q/n<s_0<b$. Let $N'$ be the
series composition of two parallel copies of $A$ and two parallel
copies of $N$. Each of the two parallel compositions has flow value
zero when its two copies carry opposite values, so
$0\in S(N')$. In any flow on $N'$ under the strict bounds, the value of
the pair of copies of $N$ has norm less than $2b$. If the values of the
two copies of $A$ had short representatives of the same sign, their sum
would have norm greater than
\[
 \min\{2q,p-2q-2h\}>2b ,
\]
since $2b\le q$, $h<b$ and $p>4q$. Their signs are therefore opposite,
and the norm of their sum is less than $nb-q=h$. Hence
\[
 b(N')\le h<b .
\]

It remains to verify (a) and (b) for $N'$. In a parallel composition
the minimum sizes of cuts separating the terminals add. In a series
composition a cut separating the outer terminals separates the
terminals of at least one factor, and a cut with the outer terminals on
one side and the identified vertex on the other separates the terminals
of both factors. For $A$ this gives minimum size at least one for cuts
separating its terminals, and at least $nw+1\ge5$ for cuts of the
second kind. In $N'$ the two parallel factors have minimum sizes at
least $2$ and $2w$. A cut separating the terminals of $N'$ therefore
has size at least two, and a cut with both terminals of $N'$ on one
side and the identified vertex of $N'$ on the other has size at least
$2+2w\ge6$. Consider one of the remaining cuts with both terminals of
$N'$ on one side. If the identified vertex of a copy of $A$ lies on the
other side, the cut has at least $nw+1\ge5$ edges in that copy.
Otherwise a distinguished vertex on the other side belongs to a copy of
$N$ whose terminals are on the first side, and at least five edges of
that copy are in the cut, by (b).

\textit{Conclusion.}
In Case~1, and in Case~2 when $h>0$, the bound $b(N')$ is less than $p/2$,
hence an integer, and $1\le b(N')<b$. We repeat the step with $N'$ in
place of $N$. The bound decreases each time, and when it equals $1$ we
are in Case~2 with $h=0$. The construction therefore ends with a pair
$(H',X')$ as required.
\end{proof}

\section{Joining multipoles along an incidence graph}\label{sec:projective}

\narrowmeasure
Let $\ell$ be a prime. The projective plane $\PG(2,\ell)$ over the field
with $\ell$ elements has $n_\ell=\ell^2+\ell+1$ points and as many
lines. Every line contains $\ell+1$ points, every point lies on $\ell+1$
lines, and two points lie on exactly one line. Let $I_\ell$ be the
point--line incidence graph. It is simple, bipartite and
$(\ell+1)$-regular, and it has no $4$-cycles, so its girth is at least
$6$. K\H{o}nig's theorem~\bothcite{Kon16} shows that its edges can be
coloured with $0,1,\dots,\ell$ so that every colour class is a perfect
matching.

\begin{lemma}\label{lem:robust}
Let $\ell\ge5$. Deleting from $I_\ell$ any set of at most five vertices and
edges leaves a connected graph.
\end{lemma}

\begin{proof}
Call a line \emph{bad} if it is deleted or incident with a deleted edge.
The bad lines and the deleted points number at most five, and together
they cover at most $5(\ell+1)<n_\ell$ points. Choose a point $R$ that is
neither deleted nor on a bad line. For every remaining point $P\ne R$,
the line $PR$ is not bad, so $P$ is joined to $R$ through it. Every
remaining line has $\ell+1\ge6$ incidences, at most five of which are
destroyed, so it is adjacent to a remaining point.
\end{proof}

Let $M$ be a cubic multipole whose $\ell+1$ dangling edges are labelled
$0,1,\dots,\ell$. The graph $G(M,\ell)$ consists of a copy $M_x$ of $M$
for every vertex $x$ of $I_\ell$, where for every edge $x\Lambda$ of
$I_\ell$ of colour $i$ the dangling edge $i$ of $M_x$ is joined to the
dangling edge $i$ of $M_\Lambda$. If $f$ is a modular flow on $M$ with
modulus $r$, let the copies at points carry $f$ and the copies at lines
carry $-f$. Joined dangling edges then carry opposite outward values,
so this defines a modular flow on $G(M,\ell)$ with modulus $r$ and with
the same bounds on the norms of the edge values.

\begin{proposition}\label{prop:closure}
Let $\ell\ge5$ be a prime and let $M$ be a connected cubic multipole
with $\ell+1$ dangling edges and satisfying \eqref{eq:cycle-boundary}.
Then $G(M,\ell)$ is a connected cubic graph of cyclic edge-connectivity
at least $5$. If $M$ is simple and has girth $5$, then $G(M,\ell)$ is
simple and has girth $5$ and cyclic edge-connectivity exactly $5$.
\end{proposition}

\begin{proof}
Write $G=G(M,\ell)$. It is connected because $M$ and $I_\ell$ are.
Suppose that $\bd W$ is an edge cut of $G$ with at most four edges such
that $G[W]$ and $G-W$ contain cycles. A copy of $M$ that meets both $W$
and its complement contains an edge of the cut, because $M$ is
connected. Delete from $I_\ell$ the vertices that correspond to these
copies, and the edges that correspond to cut edges between two copies
lying entirely on opposite sides. At most four vertices and edges are
deleted, so the rest of $I_\ell$ is connected by \cref{lem:robust}, and
all copies that lie entirely on one side lie on the same side. We may
assume that this side is the complement of $W$. Then $W$ meets at most
four copies, and the corresponding vertices of $I_\ell$ induce a
forest, since $I_\ell$ has girth at least six.

Let $C$ be a component of $G[W]$ that contains a cycle. For each copy,
consider the components of the subgraph that $C$ induces in that copy,
and let $h$ be their total number. Contracting each of these components
to a vertex turns $C$ into a connected graph whose edges correspond to
distinct edges of the forest in $I_\ell$. A cycle in it would give a
closed trail in the forest, so it is a tree with $h-1$ edges. Hence one
of the $h$ components contains a cycle. Its boundary in its copy
of $M$ has size at least five by \eqref{eq:cycle-boundary}, and each of
the other $h-1$ boundaries has size at least three, by
\eqref{eq:forest} or by \eqref{eq:cycle-boundary}. Every edge leaving
$C$ lies in $\bd W$, and each of the $h-1$ joining edges is counted in
two of the boundaries. It follows that
\[
 |\bd W|\ge 5+3(h-1)-2(h-1)\ge5 ,
\]
a contradiction. Thus $G$ is cyclically $5$-edge-connected.

Now let $M$ be simple of girth five. Since $I_\ell$ is simple, two
copies are joined by at most one edge, and $G$ is simple. A cycle of $G$
that is not contained in one copy passes through distinct edges between
copies. These correspond to the edges of a closed trail in $I_\ell$, so
there are at least six of them. Hence $G$ has girth five. A $5$-cycle of
$G$ has five edges in its boundary, and another copy contains a cycle.
Hence $\lambda_c(G)=5$.
\end{proof}

\section{Replacing vertices by cubic multipoles}\label{sec:cubic}

\narrowmeasure
In this section $p$ and $q$ are integers with $p>4q>0$, and all flows
are modular $(p,q)$-flows. The flow counterpart of Kochol's
superposition~\bothcite{Koc02} is the device of Luko\v{t}ka and
\v{S}koviera~\citep{LS11} of replacing a vertex by a cubic multipole so
as to keep a prescribed circular flow number. When a vertex is replaced by a
multipole, summing the conservation equations over the vertices of the
multipole recovers the equation at the original vertex, as in
\citep[Proposition~3.4]{GMM21}. We need multipoles with an additional
property of their cuts.

\subsection{Multipoles with prescribed values on their dangling edges}

\begin{lemma}\label{lem:shell}
Let $x_1,\ldots,x_k\in\{q,\ldots,p-q\}$ sum to zero modulo $p$, where $k\ge5$.
There is a connected simple cubic $k$-pole $M$ with the following
properties.
\begin{enumerate}
\item $M$ has a modular $(p,q)$-flow whose outward values on the dangling
edges are $x_1,\ldots,x_k$.
\item For every partition of $V(M)$ into two parts with at most four
internal edges between them, one part induces a forest each of whose
components is incident with at most one dangling edge.
\item The dangling edges are at $k$ distinct vertices.
\item $M$ has three pairwise disjoint internal edges.
\end{enumerate}
\end{lemma}

\begin{proof}
We first show that the list $x_1,\ldots,x_k$ can be built from triples
and pairs of values that sum to zero. From these we assemble a
multipole with the prescribed outward values, make it connected, and
cut it down to a tree. Copies of the tree, joined along an incidence
graph with one vertex removed, give the required $k$-pole.

Write $D=\{q,\ldots,p-q\}$, regarded as a set of residues modulo $p$.
Consider the abelian group with generators $[i]$ for $i\in D$, relations
$[i]+[-i]=0$, and relations $[a]+[b]=[a+b]$ when $a,b,a+b\in D$.
For $q\le j<p-2q$, comparing $(j+1)+q$ and $j+(q+1)$ gives
$[j+1]-[j]=d$, where $d=[q+1]-[q]$. Negation gives the same equality for
$2q\le j<p-q$. The two ranges cover all pairs of consecutive elements of
$D$. Using $[2q]=2[q]$ now gives $[i]=id$ throughout $D$, and negation
gives $pd=0$. The homomorphism $[i]\mapsto i$ onto $\Z/p\Z$ sends $d$ to
$1$, so it is an isomorphism.

The multiplicity vector of any list of elements of $D$ that sums to zero
is therefore an integer combination of the vectors of triples summing to
zero and of pairs $\{i,-i\}$ of opposite values, the pair $\{p/2,p/2\}$
included when $p$ is even. A triple with a negative coefficient can be
replaced by the triple of the opposite values minus the three pairs
formed by its entries and their opposites, so we may assume that all
triples have positive coefficients. Realise each triple, as many times
as its coefficient indicates, by a vertex with three dangling edges, and
each pair with a positive coefficient in the same way by an isolated
edge, with the given outward values. Here we collect the coefficients of each unordered pair before
constructing its isolated edges. For a pair with coefficient $-m<0$,
join $m$ pairs of dangling edges bearing these opposite values.
There are enough such edges because the prescribed multiplicities
are nonnegative and no isolated edge carries either value. If the
two values coincide, this requires $2m$ occurrences. The free ends
that remain carry the prescribed values. If $k$ is odd, we apply the
construction to the list enlarged by the triple $(q,q,p-2q)$, marking
three free ends with those values for later use.

\adaptivemeasure
Discard the components without free ends. In each remaining component,
choose an edge, with value $x$ say, and subdivide it twice. Replace the
middle edge by two parallel edges whose values sum to $x$. One of these
values can be taken to be $q$ or $-q$, since
$[q,p-2q]\cup[2q,p-q]=[q,p-q]$, and we orient that edge so that its
value is $q$. Now permute the heads of these oriented edges cyclically
among the components. Conservation still holds. The other parallel edge
keeps each original component connected, so the permutation yields a
connected multipole.

Choose a spanning tree and sever each internal edge outside it,
giving the two new dangling edges opposite outward values. The result
is a cubic multipole whose vertices and internal edges form a tree. Its
dangling edges carry the prescribed values, the values of the additional
triple if it was used, and some pairs of opposite values, so their
number is even. To increase this number by two, subdivide an edge twice
and add one dangling edge at each new vertex, with outward values $q$
and $-q$ in the order that keeps the middle edge within the bounds.
Repeat this until the number of dangling edges is $\ell+1$ for a prime
$\ell$, and label the dangling edges $0,1,\dots,\ell$. Then $\ell\ge5$,
because $\ell+1\ge k\ge5$.

Remove a vertex $w$ from the incidence graph $I_\ell$ of
\cref{sec:projective}. Put a copy of the tree multipole at every
remaining vertex and join the dangling edges of the copies according to
the edge colours of $I_\ell$, as in the construction of $G(M,\ell)$,
with opposite flows on the two classes of the bipartition. Exactly one
dangling edge remains at each neighbour of $w$, and these neighbours lie
in the same class; we choose the class of $w$ so that the remaining
dangling edges carry the outward values of the tree multipole. Keep the
$k$ dangling edges with the prescribed values, join the two dangling
edges of each pair of opposite values, and, if the additional triple was
used, join its three dangling edges to a new vertex. Each added edge joins two
distinct copies that were not joined before, or joins a copy to the new
vertex. The resulting $k$-pole is simple and connected, and its dangling
edges are at distinct vertices. One internal edge of the tree in each of
three distinct copies gives (iv).

It remains to prove (ii). Consider a partition of
the vertex set with at most four internal edges between the two parts.
Each copy of the tree that meets both parts contains one of these
edges. Delete from $I_\ell$ the vertex $w$, the vertices of those
copies, and the edges that correspond to edges between copies lying
entirely in different parts. At most five vertices and edges are
deleted, so by \cref{lem:robust} one part contains every copy that lies
entirely in one part. The other part therefore meets at most four
copies, and it may contain the new vertex. Leaving aside the new vertex
and the joins made after the copies were assembled, the other part
induces a forest, because $I_\ell$ has girth at least six. A component
of this forest contains at most one dangling edge that corresponds to
an edge at $w$: distinct neighbours of $w$ have distance at least four
in $I_\ell-w$, so a path joining their copies meets at least five
copies. Joining the pairs of opposite values, or the triple through the
new vertex, therefore connects distinct components of this forest, each
component takes part in at most one of these joins, and none of the
components involved meets a prescribed dangling edge. Thus the other
part still induces a forest, and each of its components meets at most
one prescribed dangling edge.
\end{proof}

\subsection{Construction of the cubic graphs}

To \emph{extend} a dangling edge of a cubic multipole is to attach its
free end to a new vertex and to add two dangling edges at that vertex.
The resulting cubic multipole has one more dangling edge.

\begin{proposition}\label{prop:expand}
Let $(H,X)$ satisfy the cut conditions of \cref{sec:descent}. If $H$ has
a modular $(p,q)$-flow and no strict one, then infinitely
many pairwise non-isomorphic strong snarks of girth $5$ and cyclic
edge-connectivity $5$ have circular flow number $p/q$.
\end{proposition}

\begin{proof}
We replace the vertices of $X$ by the multipoles of \cref{lem:shell} to
obtain a cubic graph $F$, sever three edges of $F$ to obtain a $6$-pole
$M$ without a strict flow, and join copies of extensions of $M$ along
the incidence graphs $I_\ell$.

\textit{Two additional pentagons.}
Choose a vertex $x_0\in X$, add two disjoint $5$-cycles, and join every
new vertex to $x_0$ by an edge, which we call a spoke. On each new cycle
the values $(1,2,1,2,3)$ modulo four in cyclic order, together with
their consecutive differences on the spokes, satisfy conservation at the
new vertices; the spoke values are nonzero modulo four and sum to zero.
Multiplied by $p/4$, they lie strictly within the bounds. Hence the
enlarged multigraph has a modular $(p,q)$-flow. In any flow on it the
values of the five spokes of each cycle sum to zero at $x_0$, so its
restriction to $H$ is a flow, and the enlarged multigraph has no strict
flow. The cut conditions persist. A cut separating two vertices of $X$
contains such a cut of $H$. A set disjoint from $X$ whose induced
subgraph contains a cycle either contains one of the two new cycles,
and then its boundary contains five spokes, or contains a cycle among
the original vertices. We denote the enlarged multigraph again by $H$.
Every vertex of $X$ now has degree at least five, by the first cut
condition if $|X|\ge2$ and by the spokes if $|X|=1$.

\textit{The cubic graph $F$.}
Take a modular $(p,q)$-flow on $H$ and real representatives in
$[q,p-q]$ of its values. By \cref{lem:integral-bounds} there is an
assignment of integers in $[q,p-q]$ with the same divergence at every
vertex, that is, a modular $(p,q)$-flow with values in
$\{q,\ldots,p-q\}$. For each vertex of $X$, apply \cref{lem:shell} to
the outward values of this flow on the edges at that vertex, and replace
the vertex by the resulting multipole, joining its dangling edges to
the edges at the vertex according to their values. We call these
multipoles the \emph{replacements}. The resulting graph $F$ is connected
and cubic. It is simple, because the replacements are simple, their
dangling edges are at distinct vertices, and the vertices outside $X$
induce a simple graph. It has a modular $(p,q)$-flow. Summing the
conservation equations over a replacement recovers the equation at the
original vertex, so a strict flow on $F$ would give a strict flow on
$H$. Hence $F$ has no strict flow.

\textit{Cuts of $F$.}
Suppose that $F$ has a cyclic edge cut of size at most four. For each
replacement that meets both sides, \cref{lem:shell} provides a side such
that the part of the replacement on that side induces a forest whose
components each meet at most one dangling edge. By \eqref{eq:forest}, at
least two edges of the cut leave each such component inside the
replacement. Moving these parts to the other side therefore does not
increase the size of the cut. After this has been done for every
replacement, contract the replacements. The result is a cut of $H$ of
size at most four, so all vertices of $X$ lie on one of its sides. The
other side of the original cut consists of vertices outside $X$ and of
the parts that were moved. Each component of a moved part is a tree
joined to the rest of that side by at most one edge, so every cycle on
that side lies among the vertices outside $X$. These vertices form a
side of the cut of $H$ that is disjoint from $X$, which contradicts the
second cut condition. Therefore $F$ is cyclically $5$-edge-connected. A
cycle of length at most four would have at most four edges leaving it,
and the remaining vertices would induce a graph with a cycle by
\eqref{eq:forest}, since $F$ has more than six vertices. Hence $F$ has
girth at least five, and each of the two added $5$-cycles shows that
the girth and the cyclic edge-connectivity are exactly five.

\textit{The $6$-pole $M$.}
In one replacement choose three pairwise disjoint internal edges, which
exist by \cref{lem:shell}, and sever them. Let $M$ be the resulting
$6$-pole. It is connected: a cut of $F$ of size at most three has a
side that induces a forest, this side is a single vertex by
\eqref{eq:forest}, and a matching does not contain all three edges at a
vertex. The flow on $F$ is a modular $(p,q)$-flow on $M$. The six
outward values of any flow on $M$ sum to zero, and all six dangling
edges lie in one replacement, so summing over that replacement again
recovers the equation at the original vertex. Hence $M$ has no strict
flow. A $3$-edge-colouring of $M$ would yield, by \cref{lem:colouring},
a nowhere-zero integer $4$-flow, and multiplying it by $p/4$ would give
a strict flow. Hence $M$ has no $3$-edge-colouring. Finally, $M$ is
simple of girth five, since it contains the two added $5$-cycles.

\narrowmeasure
The multipole $M$ satisfies \eqref{eq:cycle-boundary}. Let $U$ be a set
of vertices for which $M[U]$ contains a cycle. Severing edges does not
decrease the boundary of $U$, so we may assume that the boundary of $U$
in $F$ has at most four edges. Then the complement of $U$ is empty or
induces a forest in $F$, which by \eqref{eq:forest} has at most two
vertices and boundary of size at least three. If the complement is
empty, all six dangling edges are in the boundary. Otherwise one of the
three severed edges has both ends in $U$, and severing it adds two
dangling edges to the boundary.

\textit{The snarks.}
Let $\ell\ge5$ be a prime. Extend dangling edges of $M$ until there are
$\ell+1$ dangling edges, and let $M_\ell$ be the resulting multipole.
The interval $[q,p-q]$ has length greater than $p/2$, so every residue
is a sum of two residues with representatives in this interval, and the
flow on $M$ extends to a modular $(p,q)$-flow on $M_\ell$. A strict flow
on $M_\ell$ would restrict to one on $M$, so there is none. Each extension preserves
\eqref{eq:cycle-boundary}: the new vertex has only one internal edge, so
removing it from a vertex set keeps the cycles of the set, and it
lowers the size of the boundary by $1$ or by $3$. The multipole $M_\ell$
is connected and simple and has girth five.

Let $G_\ell=G(M_\ell,\ell)$. By \cref{sec:projective} it has a modular
$(p,q)$-flow. A strict flow on $G_\ell$ would restrict to a strict flow
on a copy of $M_\ell$. Hence $\Phic(G_\ell)=p/q$ by
\cref{cor:criterion}, and in particular $G_\ell$ has no
$3$-edge-colouring. By \cref{prop:closure}, $G_\ell$ is a connected
simple cubic graph of girth five and cyclic edge-connectivity five, so
it is a snark. Its copies of $M_\ell$ contain pairwise disjoint copies
of $M$, which has no $3$-edge-colouring, and $G_\ell$ is strong by
\cref{lem:strong}. With $m=|V(M)|$, the order of $G_\ell$ is
$2(\ell^2+\ell+1)(m+\ell-5)$, which increases strictly with $\ell$, so
the graphs $G_\ell$ are pairwise non-isomorphic.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Let $H_5$ be the graph constructed in \cref{sec:closure} from five
copies of $L$, and let $X=\{z\}$. The pair $(H_5,X)$ satisfies the cut
conditions of \cref{sec:descent}: the first is void, and the second is
the second assertion of \cref{lem:seed-cuts}. By \cref{lem:seed-flow},
$H_5$ has no strict modular $(14,3)$-flow.

Write $\rho=p/q$ with positive integers $p,q$, so that $4<p/q\le14/3$.
A strict modular $(p,q)$-flow on $H_5$, multiplied by $14/p$, would be a
flow with modulus $14$ in which every edge value has norm greater than
$14q/p\ge3$, that is, a strict modular $(14,3)$-flow. Hence $H_5$ has no
strict modular $(p,q)$-flow. \Cref{thm:descent} gives a pair $(H',X')$
that satisfies the cut conditions such that $H'$ has a modular
$(p,q)$-flow and no strict one, and \cref{prop:expand} applied to
$(H',X')$ gives the snarks of \cref{thm:main}.
\end{proof}

\section{Open problems}\label{sec:remarks}

\narrowmeasure
\Cref{thm:main} leaves open which numbers in $(14/3,5)$ are circular
flow numbers of cyclically $5$-edge-connected snarks. The value $5$ is
attained by the Petersen graph, and the question whether any other
cyclically $5$-edge-connected snark attains it goes back to the strong
circular $5$-flow conjecture of Mohar~\bothcite{Moh03} that every snark
other than the Petersen graph has circular flow number less than $5$. M\'a\v{c}ajov\'a and
Raspaud~\bothcite{MR06} disproved the conjecture by constructing
infinitely many cyclically $4$-edge-connected snarks with circular flow
number $5$. Further snarks with circular flow number $5$ were
constructed by Esperet, Mazzuoccolo and Tarsi~\citep{EMT16} and by
Goedgebeur, Mattiolo and Mazzuoccolo~\citep{GMM21}.

\begin{problem}\label{prob:above}
Which rational numbers in $(14/3,5)$ occur as circular flow numbers of
cyclically $5$-edge-connected snarks? Is the Petersen graph the only
cyclically $5$-edge-connected snark with circular flow number $5$?
\end{problem}

The second question is \citep[Problem~6.4]{GMM21}.
Esperet, Mazzuoccolo and Tarsi \citep[Problem~35]{EMT16} ask the
related question for cyclically $5$-edge-connected graphs that need
not be cubic, with circular flow number at least $5$.

The proof of \cref{thm:main} extends to every pair $(H,X)$ that satisfies
the cut conditions of \cref{sec:descent}. If $\rho=p/q$ is a rational
number with $4<\rho\le\Phic(H)$, then $H$ has no strict modular
$(p,q)$-flow by \citep[Proposition~11]{EMT16}. By
\cref{thm:descent,prop:expand} there are infinitely many pairwise
non-isomorphic strong snarks of girth $5$ and cyclic edge-connectivity
$5$ with circular flow number $\rho$.

\begin{problem}\label{prob:order}
For a rational number $\rho$ with $4<\rho\le14/3$, determine the least
order of a cyclically $5$-edge-connected snark with circular flow number
$\rho$.
\end{problem}

A connected cubic graph with circular flow number $a/b$ in lowest terms has order
at least $2(a-2)$ by \citep[Theorem~2.3]{LS08}. For $\rho=9/2$ the least
order in \cref{prob:order} is $20$, attained by the flower snark $J_5$,
because the Petersen graph is the only cyclically $5$-edge-connected
snark of order below $20$ \citep[Table~2]{BGHM13}. For $\rho=14/3$ it
lies between $38$ and $184$. The upper bound comes from $G_{184}$. No
snark of order below $36$ has circular flow number $14/3$, and exactly
seventeen snarks of order $36$ do \citep[Table~1]{GMM20}. We checked by
computer that each of these seventeen, taken from the list of snarks
generated in \citep{BGHM13}, has eight vertices inducing ten edges.
To reproduce the test, start with each vertex in turn and add one
neighbour of the current set at a time until the set has eight
vertices. This enumerates all connected sets of that size. A set
inducing ten edges has $3\cdot8-2\cdot10=4$ edges leaving it, and
its complement has $28$ vertices and $40$ edges. Both sides therefore
contain cycles. This excludes all seventeen graphs, so the least
order is at least $38$.

\appendix

\Needspace{12\baselineskip}
\section{A circular \texorpdfstring{$14/3$}{14/3}-flow on \texorpdfstring{$G_{184}$}{G184}}\label{sec:g184-flow}

Figures~\hyperlink{gp:fig:triad-flow}{5} and~\hyperlink{gp:fig:negator-flow}{6} define a modular $(14,3)$-flow on
$G_{184}$. Every arrow carries three residues modulo $14$, which are the
values of the edge in the first, second and third copy of $L$, in the
direction of the arrow. The arrows on the dangling edges of the
fragments point out of the fragments. The edges on the paths $a,b,c$ and
$x,y,w$, the edge marked $\mathrm{in}$ and the edge from $c$ to $z$
carry the following values, in the directions shown.
\[
\begin{gathered}
\mathrm{in}\overset{3,6,3}{\longleftarrow}a\overset{3,11,8}{\longrightarrow}b\overset{6,3,3}{\longrightarrow}c\overset{11,10,7}{\longrightarrow}z\\[4pt]
x\overset{8,3,11}{\longrightarrow}y\overset{3,6,3}{\longrightarrow}w.
\end{gathered}
\]
The outward values on two joined dangling edges sum to zero modulo $14$;
at a join between two copies of $L$ the output pair of one copy meets
the input pair of the next. At $z$ the three incoming values sum to
$28$. At a vertex of a fragment the conservation equation is checked
separately in each copy: for instance, at the lower central interior
vertex of $T_2$ one has $(3,3,9)+(4,7,8)\equiv(7,10,3)$ componentwise
modulo $14$. The equations at the six vertices $a,b,c,x,y,w$ involve the
values on the dangling edges of the adjacent fragments and the values
displayed above. All values have representatives in $[3,11]$, so after
division by three \cref{lem:lifting} gives a circular nowhere-zero
$14/3$-flow on $G_{184}$.

\begin{figure}[tb]
\hypertarget{gp:fig:triad-flow}{}%
\centering
\begin{tikzpicture}[x=1.04cm,y=1cm]
\begin{scope}[shift={(6.56,0)}]
\draw[current] (1.240,0.250) -- node[reading,right=2pt,pos=.58] {$ 11,3,6 $} (2.450,-1.750);
\draw[current] (2.450,-1.750) -- node[reading,above,pos=.54] {$ 7,10,3 $} (0.000,-1.000);
\draw[current] (0.000,-1.000) -- node[reading,above,pos=.54] {$ 3,3,9 $} (-2.450,-1.750);
\draw[current] (-2.450,-1.750) -- node[reading,left=2pt,pos=.40] {$ 9,7,6 $} (0.000,2.300);
\draw[current] (0.000,2.300) -- node[reading,right=2pt,pos=.55] {$ 3,11,11 $} (1.240,0.250);
\draw[current] (-2.450,-1.750) -- node[reading,below=1pt,pos=.53] {$ 8,10,3 $} (-0.800,-1.750);
\draw[current] (-0.800,-1.750) -- node[reading,below=1pt,pos=.50] {$ 3,4,6 $} (0.800,-1.750);
\draw[current] (0.800,-1.750) -- node[reading,below=1pt,pos=.47] {$ 10,7,11 $} (2.450,-1.750);
\draw[current] (0.000,-1.000) -- node[reading,left,pos=.55] {$ 4,7,8 $} (0.000,-0.180);
\draw[current] (0.000,-0.180) -- node[reading,right,pos=.52] {$ 11,11,11 $} (0.000,0.610);
\draw[current] (0.000,0.610) -- node[reading,right,pos=.18] {$ 8,4,5 $} (0.000,2.300);
\draw[current] (1.240,0.250) -- (1.800,0.590) node[reading,right] {$ 6,8,5 $};
\draw[current] (0.800,-1.750) -- (0.800,-2.340) node[reading,below] {$ 7,11,9 $};
\draw[current] (-0.800,-1.750) -- (-0.800,-2.340) node[reading,below] {$ 5,6,11 $};
\draw[current] (0.000,-0.180) -- (0.720,-0.180) node[reading,below=1.5pt,pos=.88] {$ 7,10,11 $};
\draw[current] (0.000,0.610) -- (-0.780,0.610) node[reading,below=1.5pt,pos=.62] {$ 3,7,6 $};
\fill (0.000,2.300) circle[radius=1.55pt];
\fill (-2.450,-1.750) circle[radius=1.55pt];
\fill (2.450,-1.750) circle[radius=1.55pt];
\fill (0.000,-1.000) circle[radius=1.55pt];
\fill (0.800,-1.750) circle[radius=1.55pt];
\fill (-0.800,-1.750) circle[radius=1.55pt];
\fill (1.240,0.250) circle[radius=1.55pt];
\fill (0.000,0.610) circle[radius=1.55pt];
\fill (0.000,-0.180) circle[radius=1.55pt];
\node at (0,-2.99) {$ T_2 $};
\end{scope}
\begin{scope}[shift={(0,0)}]
\draw[current] (1.240,0.250) -- node[reading,right=2pt,pos=.58] {$ 8,7,6 $} (2.450,-1.750);
\draw[current] (2.450,-1.750) -- node[reading,above,pos=.54] {$ 3,10,3 $} (0.000,-1.000);
\draw[current] (0.000,-1.000) -- node[reading,above,pos=.54] {$ 6,7,11 $} (-2.450,-1.750);
\draw[current] (-2.450,-1.750) -- node[reading,left=2pt,pos=.40] {$ 10,10,5 $} (0.000,2.300);
\draw[current] (0.000,2.300) -- node[reading,right=2pt,pos=.55] {$ 5,3,10 $} (1.240,0.250);
\draw[current] (-2.450,-1.750) -- node[reading,below=1pt,pos=.53] {$ 10,11,6 $} (-0.800,-1.750);
\draw[current] (-0.800,-1.750) -- node[reading,below=1pt,pos=.50] {$ 3,7,3 $} (0.800,-1.750);
\draw[current] (0.800,-1.750) -- node[reading,below=1pt,pos=.47] {$ 9,3,11 $} (2.450,-1.750);
\draw[current] (0.000,-1.000) -- node[reading,left,pos=.55] {$ 11,3,6 $} (0.000,-0.180);
\draw[current] (0.000,-0.180) -- node[reading,right,pos=.52] {$ 3,11,11 $} (0.000,0.610);
\draw[current] (0.000,0.610) -- node[reading,right,pos=.18] {$ 9,7,5 $} (0.000,2.300);
\draw[current] (1.240,0.250) -- (1.800,0.590) node[reading,right] {$ 11,10,4 $};
\draw[current] (0.800,-1.750) -- (0.800,-2.340) node[reading,below] {$ 8,4,6 $};
\draw[current] (-0.800,-1.750) -- (-0.800,-2.340) node[reading,below] {$ 7,4,3 $};
\draw[current] (0.000,-0.180) -- (0.720,-0.180) node[reading,below=1.5pt,pos=.88] {$ 8,6,9 $};
\draw[current] (0.000,0.610) -- (-0.780,0.610) node[reading,below=1.5pt,pos=.62] {$ 8,4,6 $};
\fill (0.000,2.300) circle[radius=1.55pt];
\fill (-2.450,-1.750) circle[radius=1.55pt];
\fill (2.450,-1.750) circle[radius=1.55pt];
\fill (0.000,-1.000) circle[radius=1.55pt];
\fill (0.800,-1.750) circle[radius=1.55pt];
\fill (-0.800,-1.750) circle[radius=1.55pt];
\fill (1.240,0.250) circle[radius=1.55pt];
\fill (0.000,0.610) circle[radius=1.55pt];
\fill (0.000,-0.180) circle[radius=1.55pt];
\node at (0,-2.99) {$ T_1 $};
\end{scope}
\begin{scope}[shift={(3.28,-6.1)}]
\draw[current] (1.240,0.250) -- node[reading,right=2pt,pos=.58] {$ 10,7,10 $} (2.450,-1.750);
\draw[current] (2.450,-1.750) -- node[reading,above,pos=.54] {$ 5,4,7 $} (0.000,-1.000);
\draw[current] (0.000,-1.000) -- node[reading,above,pos=.54] {$ 10,9,4 $} (-2.450,-1.750);
\draw[current] (-2.450,-1.750) -- node[reading,left=2pt,pos=.40] {$ 3,3,8 $} (0.000,2.300);
\draw[current] (0.000,2.300) -- node[reading,right=2pt,pos=.55] {$ 6,11,5 $} (1.240,0.250);
\draw[current] (-2.450,-1.750) -- node[reading,below=1pt,pos=.53] {$ 7,6,10 $} (-0.800,-1.750);
\draw[current] (-0.800,-1.750) -- node[reading,below=1pt,pos=.50] {$ 4,3,3 $} (0.800,-1.750);
\draw[current] (0.800,-1.750) -- node[reading,below=1pt,pos=.47] {$ 9,11,11 $} (2.450,-1.750);
\draw[current] (0.000,-1.000) -- node[reading,left,pos=.55] {$ 9,9,3 $} (0.000,-0.180);
\draw[current] (0.000,-0.180) -- node[reading,right,pos=.52] {$ 6,3,8 $} (0.000,0.610);
\draw[current] (0.000,0.610) -- node[reading,right,pos=.18] {$ 3,8,11 $} (0.000,2.300);
\draw[current] (1.240,0.250) -- (1.800,0.590) node[reading,right] {$ 10,4,9 $};
\draw[current] (0.800,-1.750) -- (0.800,-2.340) node[reading,below] {$ 9,6,6 $};
\draw[current] (-0.800,-1.750) -- (-0.800,-2.340) node[reading,below] {$ 3,3,7 $};
\draw[current] (0.000,-0.180) -- (0.720,-0.180) node[reading,below=1.5pt,pos=.88] {$ 3,6,9 $};
\draw[current] (0.000,0.610) -- (-0.780,0.610) node[reading,below=1.5pt,pos=.62] {$ 3,9,11 $};
\fill (0.000,2.300) circle[radius=1.55pt];
\fill (-2.450,-1.750) circle[radius=1.55pt];
\fill (2.450,-1.750) circle[radius=1.55pt];
\fill (0.000,-1.000) circle[radius=1.55pt];
\fill (0.800,-1.750) circle[radius=1.55pt];
\fill (-0.800,-1.750) circle[radius=1.55pt];
\fill (1.240,0.250) circle[radius=1.55pt];
\fill (0.000,0.610) circle[radius=1.55pt];
\fill (0.000,-0.180) circle[radius=1.55pt];
\node at (0,-2.99) {$ T_3 $};
\end{scope}

\end{tikzpicture}
\caption{Flow on the three triads. The three values on an arrow belong to the first, second and third copy of $L$.}
\end{figure}
\ifnum\value{figure}=5\relax\else
  \PackageError{graph-puzzles}{Check references to fig:triad-flow}{}\fi

\begin{figure}[tb]
\hypertarget{gp:fig:negator-flow}{}%
\centering
\begin{tikzpicture}[x=1.09cm,y=1cm]
\begin{scope}[shift={(0.0,-4.64)}]
\draw[current] (-1.660,0.000) -- node[reading,above left,pos=.45] {$ 3,6,11 $} (-0.940,0.930);
\draw[current] (-0.940,0.930) -- node[reading,above,pos=.50] {$ 6,11,8 $} (0.940,0.930);
\draw[current] (0.940,0.930) -- node[reading,above right,pos=.54] {$ 11,3,5 $} (1.660,0.000);
\draw[current] (-1.660,0.000) -- node[reading,below left,pos=.45] {$ 7,11,6 $} (-0.940,-0.930);
\draw[current] (-0.940,-0.930) -- node[reading,below,pos=.50] {$ 4,7,10 $} (0.940,-0.930);
\draw[current] (0.940,-0.930) -- node[reading,below right,pos=.54] {$ 8,3,4 $} (1.660,0.000);
\draw[current] (-1.660,0.000) -- node[reading,above,pos=.49] {$ 4,11,11 $} (0.000,0.000);
\draw[current] (0.000,0.000) -- node[reading,above,pos=.49] {$ 9,8,5 $} (1.660,0.000);
\draw[current] (-0.940,0.930) -- (-0.940,1.520) node[reading,above] {$ 11,9,3 $};
\draw[current] (0.940,0.930) -- (0.940,1.520) node[reading,above] {$ 9,8,3 $};
\draw[current] (-0.940,-0.930) -- (-0.940,-1.520) node[reading,below] {$ 3,4,10 $};
\draw[current] (0.940,-0.930) -- (0.940,-1.520) node[reading,below] {$ 10,4,6 $};
\draw[current] (0.000,0.000) -- (0.000,-0.480) node[reading,right] {$ 9,3,6 $};
\fill (-1.660,0.000) circle[radius=1.55pt];
\fill (1.660,0.000) circle[radius=1.55pt];
\fill (-0.940,0.930) circle[radius=1.55pt];
\fill (0.940,0.930) circle[radius=1.55pt];
\fill (-0.940,-0.930) circle[radius=1.55pt];
\fill (0.940,-0.930) circle[radius=1.55pt];
\fill (0.000,0.000) circle[radius=1.55pt];
\node at (0,-1.98) {$ N_3 $};
\end{scope}
\begin{scope}[shift={(0.0,-0.0)}]
\draw[current] (-1.660,0.000) -- node[reading,above left,pos=.45] {$ 11,3,11 $} (-0.940,0.930);
\draw[current] (-0.940,0.930) -- node[reading,above,pos=.50] {$ 5,7,3 $} (0.940,0.930);
\draw[current] (0.940,0.930) -- node[reading,above right,pos=.54] {$ 11,10,6 $} (1.660,0.000);
\draw[current] (-1.660,0.000) -- node[reading,below left,pos=.45] {$ 6,8,8 $} (-0.940,-0.930);
\draw[current] (-0.940,-0.930) -- node[reading,below,pos=.50] {$ 3,4,11 $} (0.940,-0.930);
\draw[current] (0.940,-0.930) -- node[reading,below right,pos=.54] {$ 11,8,3 $} (1.660,0.000);
\draw[current] (-1.660,0.000) -- node[reading,above,pos=.49] {$ 11,3,9 $} (0.000,0.000);
\draw[current] (0.000,0.000) -- node[reading,above,pos=.49] {$ 6,10,5 $} (1.660,0.000);
\draw[current] (-0.940,0.930) -- (-0.940,1.520) node[reading,above] {$ 6,10,8 $};
\draw[current] (0.940,0.930) -- (0.940,1.520) node[reading,above] {$ 8,11,11 $};
\draw[current] (-0.940,-0.930) -- (-0.940,-1.520) node[reading,below] {$ 3,4,11 $};
\draw[current] (0.940,-0.930) -- (0.940,-1.520) node[reading,below] {$ 6,10,8 $};
\draw[current] (0.000,0.000) -- (0.000,-0.480) node[reading,right] {$ 5,7,4 $};
\fill (-1.660,0.000) circle[radius=1.55pt];
\fill (1.660,0.000) circle[radius=1.55pt];
\fill (-0.940,0.930) circle[radius=1.55pt];
\fill (0.940,0.930) circle[radius=1.55pt];
\fill (-0.940,-0.930) circle[radius=1.55pt];
\fill (0.940,-0.930) circle[radius=1.55pt];
\fill (0.000,0.000) circle[radius=1.55pt];
\node at (0,-1.98) {$ N_1 $};
\end{scope}
\begin{scope}[shift={(5.03,-4.64)}]
\draw[current] (-1.660,0.000) -- node[reading,above left,pos=.45] {$ 3,10,8 $} (-0.940,0.930);
\draw[current] (-0.940,0.930) -- node[reading,above,pos=.50] {$ 11,7,11 $} (0.940,0.930);
\draw[current] (0.940,0.930) -- node[reading,above right,pos=.54] {$ 7,11,3 $} (1.660,0.000);
\draw[current] (-1.660,0.000) -- node[reading,below left,pos=.45] {$ 3,11,11 $} (-0.940,-0.930);
\draw[current] (-0.940,-0.930) -- node[reading,below,pos=.50] {$ 6,3,3 $} (0.940,-0.930);
\draw[current] (0.940,-0.930) -- node[reading,below right,pos=.54] {$ 3,6,7 $} (1.660,0.000);
\draw[current] (-1.660,0.000) -- node[reading,above,pos=.49] {$ 8,7,9 $} (0.000,0.000);
\draw[current] (0.000,0.000) -- node[reading,above,pos=.49] {$ 4,11,4 $} (1.660,0.000);
\draw[current] (-0.940,0.930) -- (-0.940,1.520) node[reading,above] {$ 6,3,11 $};
\draw[current] (0.940,0.930) -- (0.940,1.520) node[reading,above] {$ 4,10,8 $};
\draw[current] (-0.940,-0.930) -- (-0.940,-1.520) node[reading,below] {$ 11,8,8 $};
\draw[current] (0.940,-0.930) -- (0.940,-1.520) node[reading,below] {$ 3,11,10 $};
\draw[current] (0.000,0.000) -- (0.000,-0.480) node[reading,right] {$ 4,10,5 $};
\fill (-1.660,0.000) circle[radius=1.55pt];
\fill (1.660,0.000) circle[radius=1.55pt];
\fill (-0.940,0.930) circle[radius=1.55pt];
\fill (0.940,0.930) circle[radius=1.55pt];
\fill (-0.940,-0.930) circle[radius=1.55pt];
\fill (0.940,-0.930) circle[radius=1.55pt];
\fill (0.000,0.000) circle[radius=1.55pt];
\node at (0,-1.98) {$ N_4 $};
\end{scope}
\begin{scope}[shift={(5.03,-0.0)}]
\draw[current] (-1.660,0.000) -- node[reading,above left,pos=.45] {$ 4,8,10 $} (-0.940,0.930);
\draw[current] (-0.940,0.930) -- node[reading,above,pos=.50] {$ 11,5,5 $} (0.940,0.930);
\draw[current] (0.940,0.930) -- node[reading,above right,pos=.54] {$ 6,11,11 $} (1.660,0.000);
\draw[current] (-1.660,0.000) -- node[reading,below left,pos=.45] {$ 5,9,7 $} (-0.940,-0.930);
\draw[current] (-0.940,-0.930) -- node[reading,below,pos=.50] {$ 8,4,4 $} (0.940,-0.930);
\draw[current] (0.940,-0.930) -- node[reading,below right,pos=.54] {$ 11,11,10 $} (1.660,0.000);
\draw[current] (-1.660,0.000) -- node[reading,above,pos=.49] {$ 5,11,11 $} (0.000,0.000);
\draw[current] (0.000,0.000) -- node[reading,above,pos=.49] {$ 11,6,7 $} (1.660,0.000);
\draw[current] (-0.940,0.930) -- (-0.940,1.520) node[reading,above] {$ 7,3,5 $};
\draw[current] (0.940,0.930) -- (0.940,1.520) node[reading,above] {$ 5,8,8 $};
\draw[current] (-0.940,-0.930) -- (-0.940,-1.520) node[reading,below] {$ 11,5,3 $};
\draw[current] (0.940,-0.930) -- (0.940,-1.520) node[reading,below] {$ 11,7,8 $};
\draw[current] (0.000,0.000) -- (0.000,-0.480) node[reading,right] {$ 8,5,4 $};
\fill (-1.660,0.000) circle[radius=1.55pt];
\fill (1.660,0.000) circle[radius=1.55pt];
\fill (-0.940,0.930) circle[radius=1.55pt];
\fill (0.940,0.930) circle[radius=1.55pt];
\fill (-0.940,-0.930) circle[radius=1.55pt];
\fill (0.940,-0.930) circle[radius=1.55pt];
\fill (0.000,0.000) circle[radius=1.55pt];
\node at (0,-1.98) {$ N_2 $};
\end{scope}

\end{tikzpicture}
\caption{Flow on the four negators, with the same convention as
Figure~\protect\hyperlink{gp:fig:triad-flow}{5}.}
\end{figure}
\ifnum\value{figure}=6\relax\else
  \PackageError{graph-puzzles}{Check references to fig:negator-flow}{}\fi

\section{Cuts of the 5-pole}\label{sec:five-pole-cuts}

\begin{lemma}\label{lem:five-pole-cuts}
Every set $U$ of vertices of $L$ for which $L[U]$ contains a cycle has
boundary of size at least five, that is, $L$ satisfies
\eqref{eq:cycle-boundary}.
\end{lemma}

\begin{proof}
Join the five dangling edges of $L$ to a new vertex $g$, and call the
resulting graph $L^+$. A vertex set of $L$ and its complement in
$V(L^+)$ form a partition with the same edges between its sides as the
boundary of the set in $L$. It therefore suffices to show that, in
every partition of $V(L^+)$ into two sides with at most four edges
between them, the side that does not contain $g$ induces a forest. We
first study a single fragment, then move every fragment to one side,
and finally examine what was moved.

\textit{Cuts of a fragment.}
We claim that every fragment satisfies \eqref{eq:cycle-boundary} and
that every partition of its vertex set into two nonempty parts has at
least two internal edges between the parts. Let $U$ be a set of
vertices of the Petersen graph whose induced subgraph contains a cycle
and whose boundary has at most four edges. Since the Petersen graph is
cyclically $5$-edge-connected, the complement of $U$ induces a forest,
which has at most two vertices by \eqref{eq:forest}. A vertex set of a
negator misses the three vertices of the deleted path, so its boundary
has at least five edges if it contains a cycle. For a vertex set $U$ of
a triad that contains a cycle, either the boundary in the Petersen
graph has at least five edges, and severing an edge does not decrease
it, or the complement consists of the deleted vertex $p$ alone or of
$p$ and one neighbour. In both of these last cases the two ends of the
severed edge lie in $U$, and severing it adds two edges to a boundary of size at
least three. This proves \eqref{eq:cycle-boundary} for both fragments.
Now consider a partition of the vertex set of a fragment into two
nonempty parts with $s\le1$ internal edges between them. The boundaries
of the two parts have $2s+5<10$ edges in total, so one part induces a
forest. If it has $n$ vertices and $c$ components and is incident with
$j$ dangling edges, then $s+j=n+2c$ by \eqref{eq:forest}. This is
impossible, because the five dangling edges of a fragment are at
distinct vertices, so $j\le n$, and $c\ge1$.

\textit{Moving the fragments.}
Consider a partition of $V(L^+)$ with at most four edges between its
sides, and a fragment that meets both sides, with $s\ge2$ internal
edges between its two parts. We claim that one of the parts induces a
forest and is incident with at most $s$ dangling edges of the fragment.
A part that contains a cycle has at least five vertices, and a fragment
has at most nine, so at most one part contains a cycle. Let a part
induce a forest with $n$ vertices and $c$ components, incident with
$j\le n$ dangling edges, so that $s+j=n+2c$. If $s=2$, then $c=1$ and
$j=n$: the part is a tree all of whose vertices are incident with
dangling edges. In each fragment the five vertices incident with
dangling edges induce two disjoint edges and an isolated vertex, as
Figure~\hyperlink{gp:fig:fragments}{1} shows, so $j=n\le2$ in this case. If both parts
induce forests, the one incident with fewer dangling edges is incident
with at most two, and the claim holds. Otherwise the part that induces
a forest has $n\le4$. For $s=2$ we have seen that $j\le2$. For $s=3$ the
value $j=4$ would give $n=4$ and $2c=3$, so $j\le3$. For $s=4$ we have
$j\le n\le4$. This proves the claim. Moving the part so obtained to the
other side removes $s$ edges from between the sides and adds at most
$s$.

After these moves no fragment meets both sides, and at most four edges
run between the sides. Contract each fragment to a vertex. In the
contracted graph the pairs of parallel edges form the path
$g-N_1-T_1-T_2-N_2-T_3$, and the single edges contain the three edge-disjoint
paths
\[
 g-N_4-T_3,\qquad g-c-b-T_3,\qquad g-a-N_4-x-y-w-T_3 .
\]
The other vertices are joined to these paths by the single edges $wN_2$,
$N_4N_3$, $N_3T_2$, $N_3T_1$ and $cN_1$, so the single edges form a
connected spanning subgraph. A partition whose sides are separated by
two or more pairs of parallel edges is therefore separated by at least
five edges. If the sides are separated by exactly one pair of parallel
edges, then $g$ and $T_3$ lie on different sides, and the three
displayed paths give three more edges. Hence all vertices of the path
$g-N_1-T_1-T_2-N_2-T_3$ lie on the same side. The five edge-disjoint
paths
\[
 N_3-T_1,\quad N_3-T_2,\quad N_3-N_4-g,\quad N_3-x-N_4-T_3,\quad N_3-y-w-N_2
\]
from $N_3$ to this path show that $N_3$ lies on that side, and the five
edge-disjoint paths
\[
 N_4-g,\quad N_4-a-g,\quad N_4-N_3-T_1,\quad N_4-x-N_3-T_2,\quad N_4-T_3
\]
show the same for $N_4$. Thus all seven fragments lie on the side of $g$.

\textit{The side away from $g$.}
Return to the original partition. The side that does not contain $g$
consists of the parts of fragments that were moved, which induce
forests, and of some of the six vertices $a,b,c,x,y,w$, which induce
the two paths $a-b-c$ and $x-y-w$. At most two fragments meet both
sides, since each of them has at least two of its internal edges
between the sides.

Suppose that two fragments meet both sides. Then $s=2$ for both, and
all four edges between the sides are internal edges of these two
fragments. The path $a-b-c$ is joined to $g$ and the path $x-y-w$ is
joined to four fragments, at least two of which lie entirely on the
side of $g$; hence both paths lie on the side of $g$. The side away from
$g$ thus consists of the two moved parts, each of which is a tree on at
most two vertices that are incident with dangling edges. A cycle on this
side would pass twice between the two fragments, which must then be
joined by a pair of parallel edges in the contracted graph. For each
such pair, in at least one of the two fragments the two dangling edges
concerned are at nonadjacent vertices, as Figure~\hyperlink{gp:fig:fragments}{1} shows. A
tree on at most two vertices does not contain two nonadjacent vertices,
so there is no such cycle.

Suppose that exactly one fragment meets both sides. A cycle on the side
away from $g$ leaves the moved part of this fragment and returns to it
along one of the two paths. The path $a-b-c$ is joined to each fragment
by at most one edge. The path $x-y-w$ is joined twice only to the
fragment $N_3$, by the edge from $x$ to a dangling edge of the connector
$\{i,i'\}$ and by the edge from $y$ to the dangling edge $\delta$. These two
dangling edges of the negator are at nonadjacent vertices, so the cycle
has at least five vertices. The component of the side away from $g$ that
contains the cycle consists of a tree and a path joined by two edges, so
it has exactly one cycle and as many edges as vertices. All its
vertices have degree three, so its boundary has as many edges as it has
vertices, at least five. This contradicts the bound of four edges.

Finally, if no fragment meets both sides, the side away from $g$
consists of some of the vertices $a,b,c,x,y,w$ and induces a forest.
\end{proof}

\Needspace{10\baselineskip}
\begingroup
\fontsize{10}{12}\selectfont
\setlength{\bibsep}{3pt}

\endgroup
\end{document}